\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem,array}
\usepackage{tikz}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{18354D}
\definecolor{sea}{HTML}{146C72}
\definecolor{ice}{HTML}{DDEFEF}
\definecolor{amber}{HTML}{F1C37A}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdfauthor={Max Deppert, David Fischer, Klaus Jansen},pdftitle={A singly exponential EPTAS for preemptive scheduling with class-dependent setup times}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.65em}
\setlist[itemize]{label=$\bullet$}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\OPT}{\mathrm{OPT}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\slots}{\mathcal P}
\newcommand{\grid}{\mathcal D}
\newcommand{\pool}{\mathcal S}

\newcommand{\st}{\widetilde s}
\newcommand{\drawbar}[5]{\filldraw[fill=#4,draw=ink,thin] (#1,#3) rectangle (#2,{#3+.56});
\node[font=\small] at ({(#1+#2)/2},{#3+.28}) {#5};}
\title{\vspace{-9mm}\color{ink}\bfseries A singly exponential EPTAS for preemptive scheduling with class-dependent setup times}
\author{Max Deppert$^{1}$ \qquad David Fischer$^{2}$ \qquad Klaus Jansen$^{1}$\\[4pt]
\small $^{1}$Department of Computer Science, University of Kiel, Germany\\
\small $^{2}$Czech Institute of Informatics, Robotics and Cybernetics,\\
\small Czech Technical University in Prague, Czech Republic}
\date{\small 20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the NP-hard problem $P|\mathrm{pmtn},\mathrm{setup}=s_i|C_{\max}$, the problem of scheduling $n$ jobs, which are divided into $c$ classes, on $m$ identical parallel machines while allowing preemption. For each class $i$, we are given a setup time $s_i$ that is required to be scheduled whenever a machine switches from processing a job of one class to a job of class $i$. No job may be processed on two machines at the same time. The goal is to find a schedule that minimizes the makespan.

We give an efficient polynomial-time approximation scheme (EPTAS) for this problem with run time $2^{O(\varepsilon^{-5}\log^2(2/\varepsilon))}\cdot\mathrm{poly}(L)$, where $L$ is the encoding length of the instance. This improves upon the previously best known approximation ratio of $4/3+\varepsilon$ by Deppert, Fischer and Jansen (LATIN 2026) and answers their open question for an (E)PTAS. For the special case of single-job classes, it improves the doubly exponential dependence on $1/\varepsilon$ of the EPTAS by Jansen, Klein, Maack and Rau (Math. Program. 2022) to a singly exponential one.

Our main technical contributions are as follows. We first show that the jobs of a class can be scheduled if and only if, for every $h$, its $h$ largest jobs fit into the available time, and we express this condition by auxiliary tracks that occupy at most one machine at any time. We then round the tracks of each class simultaneously, losing only one time slot per prefix of tracks. Finally, we show that the free time of any arrangement of tracks can be concentrated into at most $3m$ intervals, which allows us to insert classes with very small setup and processing times cheaply. These results yield a configuration integer program with $O(\varepsilon^{-2})$ shared constraints and $O(\varepsilon^{-1}\log(2/\varepsilon))$ constraints per class, which we solve as an $n$-fold integer program.
\end{abstract}

\section{Introduction}
In this work, we investigate the scheduling problem with setup times on identical parallel machines allowing preemption, with the objective of minimizing the makespan. This problem is denoted as $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$ in Graham notation~\cite{graham}. Formally, an instance of $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$ consists of $m$ identical and parallel machines, a set $J$ of $n$ jobs, a partition $J=J_1\cup\cdots\cup J_c$ of $J$ into $c$ nonempty and disjoint subsets called classes, a processing time $p_j>0$ for each job $j\in J$, and a setup time $s_i\ge0$ for each class $i$. Allowing preemption means that each job may be split into any number of job pieces, which may be scheduled on different machines, but no two pieces of the same job may be scheduled at the same time. We also say that a job may not be \emph{parallelized}. Before any job pieces of class $i$ are processed on a machine, a setup time $s_i$ has to be scheduled on this machine, and this setup has to be repeated whenever the machine switches to class $i$ from another class. One setup can serve any number of jobs of its class, and different jobs of the same class may be processed on several machines at the same time.

The objective is to find a feasible schedule which minimizes the makespan, i.e., the maximum completion time of any machine. Without setup times, the problem can be solved in linear time by the Wrap-Around-Rule of McNaughton~\cite{mc}. With setup times, $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$ is $\mathcal{NP}$-hard already for $m=2$~\cite{mp89}, and it is strongly $\mathcal{NP}$-hard even if every class consists of a single job~\cite{sw,jkmr}. We thus focus on approximate solutions computable in polynomial time.

\subsection{Related Work}
The problem $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$ was first introduced by Monma and Potts~\cite{mp89}, who proved its $\mathcal{NP}$-hardness. They were also the first to give constant factor approximation algorithms for the problem~\cite{mp93}, one based on list scheduling and another resembling the Wrap-Around-Rule of McNaughton~\cite{mc}; Chen~\cite{chen} later improved on these heuristics. Deppert and Jansen~\cite{dj} gave an algorithm with approximation ratio $3/2$ and run time $O(n\log n)$. In our previous work~\cite{dfj}, we improved the approximation ratio to $4/3+\varepsilon$ with run time $O(n^2\log(1/\varepsilon))$, based on a structural analysis of instances and on batch wrapping.

Notable related variations of this problem include $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$ restricted to \emph{single-job batches}, i.e., $|J_i|=1$ for all classes $i$, the splittable version $P\mid\mathrm{split},\,\mathrm{setup}=s_i\mid C_{\max}$, where jobs may also be parallelized, and the non-preemptive version $P\mid\mathrm{setup}=s_i\mid C_{\max}$. For single-job batches, Schuurman and Woeginger~\cite{sw} gave a $(4/3+\varepsilon)$-approximation, as well as a PTAS for the case of equal setup times. For $P\mid\mathrm{split},\,\mathrm{setup}=s_i\mid C_{\max}$, Xing and Zhang~\cite{xz} gave a $5/3$-approximation algorithm. For $P\mid\mathrm{setup}=s_i\mid C_{\max}$, there exists a series of constant-factor approximation algorithms~\cite{jl,mmmr}, as well as a PTAS~\cite{jl}. Jansen, Klein, Maack and Rau~\cite{jkmr} introduced EPTASs for all three variants, based on the module configuration integer program and an efficient algorithm for $n$-fold integer programs. For single-job batches, the running time of their EPTAS depends doubly exponentially on $1/\varepsilon$. Their approach charges a setup time to an individual job and does not carry over to classes, where a single setup is shared by many jobs. Interestingly, there did not yet exist an (E)PTAS for general $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$, although such schemes are known for all of the variations above. Finding one was posed as an open question in our previous work~\cite{dfj}.

\subsection{Our Contribution}
We give the first EPTAS for $P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$, which answers the open question of~\cite{dfj}.

\begin{theorem}\label{main}
For $0<\varepsilon\le1$, there is a deterministic algorithm for
$P\mid\mathrm{pmtn},\,\mathrm{setup}=s_i\mid C_{\max}$ that constructs a schedule of makespan at most $(1+\varepsilon)\OPT$ in time
\[
 2^{\,O(\varepsilon^{-5}\log^2(2/\varepsilon))}\,L^{O(1)},
\]
where $L$ is the encoding length of the instance. Between an initial scaling step and the final conversion back to the original time units, all numbers used by the algorithm are integers of magnitude polynomial in $n$ and $1/\varepsilon$ (see Section~\ref{numbers}).
\end{theorem}

The dependence of the running time on $1/\varepsilon$ is singly exponential. In particular, for single-job batches this improves upon the doubly exponential dependence of the EPTAS by Jansen et al.~\cite{jkmr}.

Our main technical contributions are as follows. The main difficulty of the problem is that reserving enough total processing time for a class does not guarantee that its jobs can be scheduled without parallelization. For example, six units of free time during the same three time units on two machines cannot process a job of length four, while six consecutive units on one machine can. We first show that the jobs of a class can be scheduled if and only if, for every $h$, the $h$ largest jobs fit into the ready time of the class (Lemma~\ref{profile}). Here, at each moment only $\min(h,a)$ of the $a$ ready machines can be used, since $h$ jobs can run on at most $h$ machines at the same time. We express this condition by at most $m$ \emph{tracks} per class, i.e., sets of time intervals which occupy at most one machine at any time (Lemma~\ref{levels}), and reduce it to $O(\varepsilon^{-1}\log(2/\varepsilon))$ linear inequalities per class (Lemma~\ref{tails}).

We then round the tracks to a time grid of slot length $\Theta(\varepsilon^2)$. Rounding each track separately could lose up to one slot per track. Instead, we round all tracks of a class simultaneously by a flow with bounds on cumulative sums, losing only one slot per prefix sum (Lemma~\ref{prefix}). This keeps the grid polynomial in $1/\varepsilon$.

Classes whose setup time and jobs are all very small are not part of this rounding and have to be inserted into the free time of the schedule. Every free interval used for these classes may require an additional setup time. We therefore show that any placement of tracks on the machines can be transformed, without changing the total length of any track and without increasing its number of time intervals, into one where the free time consists of at most $3m$ intervals (Lemma~\ref{compact}).

Finally, these structural results yield a configuration integer program with $O(\varepsilon^{-2})$ constraints shared by all classes and $O(\varepsilon^{-1}\log(2/\varepsilon))$ constraints for each class. It has the structure of a generalized $n$-fold integer program, which we solve by an augmentation algorithm with the running time of Theorem~\ref{main}.

\paragraph{Organization of this work.}
We first give some preliminary notions in Section~\ref{model}, stating the basic notation used throughout this work and giving an overview of the algorithm. In Section~\ref{tracks}, we introduce tracks and show which track lengths suffice to schedule a class. In Section~\ref{forest}, we show how to concentrate the free time of a schedule into few intervals. Section~\ref{test} introduces the integer program for a guess $T$ on the makespan. In Section~\ref{exists}, we show that the integer program has a solution if $T$ is feasible, and in Section~\ref{recover}, we construct a schedule of length $(1+O(\varepsilon))T$ from any solution. Section~\ref{numbers} describes the scaling of the instance and the search for $T$, and Section~\ref{solver} shows how to solve the integer program. We finish with a short conclusion in Section~\ref{conclusion}.

\section{Preliminaries}\label{model}
\paragraph{Notation.}
For a job $j$ we write $i(j)$ for the index of its class. A machine must spend $s_i$ uninterrupted time units setting up class $i$ before its first use and whenever it returns to $i$ after another class. While idle it can retain its setup. A setup occupies the machine alone. A machine that is already ready for a class may idle instead of performing a redundant setup of that class. There are no release dates or precedence constraints. Processing and setup times are rationals encoded in binary, and $L$ denotes the total encoding length of an instance. We measure running time in bit operations. An EPTAS has running time $g(1/\varepsilon)L^{O(1)}$ for some computable function $g$. All integer quantities depending on $\varepsilon$ are constructed from $K=\ceil{24/\varepsilon}$, and we write $\eta=1/K$.

A \emph{schedule} is a finite collection of setup intervals and processing intervals, each labeled by its machine and class, with processing intervals additionally labeled by job. It is \emph{feasible} if the intervals on each machine have disjoint interiors, each processing interval occurs while the machine retains a completed setup for its class, every job receives its full processing time, and the intervals belonging to the same job have disjoint interiors across all machines. Intervals are half open. A \emph{reservation} for a class on a machine consists of its setup followed by the time during which that setup is retained (possibly including idle time). A machine is \emph{ready} for that class in the part of its reservation after the setup. We denote the minimum makespan of a feasible schedule by $\OPT$; that this minimum is attained is shown in Section~\ref{forest}.

\paragraph{Hardness.}
The problem is strongly NP-hard even for singleton classes~\cite{sw,jkmr}; NP-hardness of the batch model goes back to Monma and Potts~\cite{mp89}. For completeness we include a short reduction. For an instance of 3-Partition~\cite{gj} with positive integers $a_1,\ldots,a_{3m}$ satisfying $B_0/4<a_j<B_0/2$ and $\sum_{j=1}^{3m}a_j=mB_0$, take $p_j=1$, $s_j=a_j-1$ (scale the integers by two first if necessary so that $s_j\ge1$). The mandatory processing and one setup per job fill exactly $mB_0$ units. Thus a schedule of makespan $B_0$ cannot repeat a setup or migrate a job, and its machine loads yield a 3-partition. Conversely, a 3-partition yields such a schedule. In a no-instance, any schedule repeating a setup has makespan at least $B_0+1/m$ by total volume; without repeated setups the integral machine loads force makespan at least $B_0+1$. Hence an FPTAS with $\varepsilon=1/(2mB_0)$ would decide the polynomially bounded instances of 3-Partition in polynomial time. Unless $\mathrm P=\mathrm{NP}$, an FPTAS is impossible.

\subsection{Overview of the algorithm}\label{overview}
We follow the dual approximation approach. Recall that $K=\ceil{24/\varepsilon}$ and $\eta=1/K$, so that $\varepsilon/25\le\eta\le\varepsilon/24$. For a guess $T$ on the makespan, our procedure either proves that no schedule of length at most $T$ exists, or it constructs a schedule of length at most $(1+16\eta)T$. A binary search over $T$ then yields Theorem~\ref{main}. We scale all times by $T$, so that the guess becomes one. The procedure consists of the following parts.

\paragraph{1. A condition for each class.}
For one class, consider its ready profile, i.e., the number of machines that are set up for the class at each time. In Section~\ref{tracks} we show that the jobs of the class fit into this ready time without parallelization if and only if, for every $h$, the $h$ largest jobs fit into the ready time. In this condition, at each moment at most $h$ of the ready machines are taken into account, because $h$ jobs that may not be parallelized can use at most $h$ machines at the same time. For example, suppose two machines are both ready during the same time interval $[0,3)$. Two jobs can use six units of this time. A single job, however, receives at most three units: it may switch between the two machines, but it cannot run on both at the same time, so at each moment it uses only one of them. We then replace machines by \emph{tracks}: sets of time intervals that occupy at most one machine at any time, but may switch between machines. A class can be scheduled if and only if, for every $h$, its $h$ longest tracks are at least as long as its $h$ longest jobs. This condition is necessary and sufficient, and it no longer refers to individual machines or jobs. Hence it suffices to decide where the tracks of each class are; which job is processed where can be computed at the very end by a maximum flow.

\paragraph{2. Discretizing time and classifying the classes.}
To turn this into an integer program, we divide the time horizon into \emph{slots} of length $\eta^2$, where $\eta\approx\varepsilon/24$. The slot boundaries form a time \emph{grid}, and we will move the endpoints of blocks to grid points. A track is then described by a \emph{pattern}, the set of slots it occupies. There are only finitely many patterns, namely at most $2^{O(\varepsilon^{-2})}$. Not all classes can be described in this way. We distinguish three kinds of classes:
\begin{itemize}
\item \emph{large-setup classes} with setup time at least $\eta$. Moving the endpoints of a block to the grid changes its length by at most two slots, i.e., by $O(\eta^2)$. Every block contains a setup of length at least $\eta$, so this loss is only an $O(\eta)$-fraction of the setup and can be paid for by stretching the schedule slightly;
\item \emph{small-setup classes with a long job}, which have a setup time smaller than $\eta$ but at least one job of length at least $\eta$. Here the setups are too short to pay for rounding each block, but the long job is long enough to pay for a loss of one slot per prefix of tracks (Part~4). We keep all jobs of such a class, including its short ones;
\item \emph{pooled classes}, for which the setup time and all jobs are smaller than $\eta$. They are too small to be described on the grid. We only reserve enough free space for them and insert them at the very end.
\end{itemize}

\paragraph{3. The integer program.}
For each non-pooled class $i$ and each pattern $U$, an integer variable $x_{iU}$ counts how many tracks of class $i$ have pattern $U$. This is a configuration integer program, a standard tool for approximation schemes in scheduling. The difference to the usual configuration IP is that a configuration does not describe the contents of one machine, but one track over the whole time horizon, which may use different machines at different times. In this respect it resembles the module configuration IP of Jansen et al.~\cite{jkmr}. The constraints (Section~\ref{test}) say:
\begin{itemize}
\item in every slot, at most $m$ tracks are active, since there are only $m$ machines;
\item enough slots remain free for the pooled classes;
\item for every class, the chosen tracks satisfy the condition from Part~1, i.e., the $h$ longest tracks dominate the $h$ longest jobs. We show that it suffices to check this condition for $O(\varepsilon^{-1}\log(2/\varepsilon))$ thresholds (Lemma~\ref{tails}), each of which is a linear inequality.
\end{itemize}
The first two kinds of constraints are shared by all classes, but there are only $O(\varepsilon^{-2})$ of them; the remaining constraints are local to one class. This is the block structure of an $n$-fold integer program, which we solve in Section~\ref{solver} in time $2^{O(\varepsilon^{-5}\log^2(2/\varepsilon))}L^{O(1)}$.

Note that the dimensions of this program depend only on $\varepsilon$: the number of slots, patterns and thresholds does not grow with $m$ or $n$. The number of machines enters only as a number, namely as the right-hand side of the slot constraints and as an upper bound on the variables $x_{iU}$, and thus only through the encoding length $L$. The same holds for the losses in the rounding steps below. Every loss is small compared to the total available machine time $m$; for instance, the at most $3m$ free gaps of Part~5 cost at most $3m\eta$ in additional setups, i.e., $O(\eta)$ per machine on average.

\paragraph{4. A feasible guess passes the test.}
In Section~\ref{exists}, we start with an (unknown) schedule of length one, stretch it by the factor $1+4\eta$, and round its tracks to the slot grid. The extra time pays for all rounding errors. The main step is to round all tracks of a class simultaneously, such that each prefix of tracks loses at most one slot in total (Lemma~\ref{prefix}). This yields a solution of the integer program. The construction is only used in the analysis; the algorithm never needs the unknown schedule.

\paragraph{5. From a solution to a schedule.}
In Section~\ref{recover}, we turn any solution of the integer program into a schedule. We assign the blocks of the tracks to machines (Lemma~\ref{intervalassign}), and move them such that the free time is concentrated into at most $3m$ intervals (Lemma~\ref{compact}, Section~\ref{forest}). We then insert a short window before each slot to restore the exact setup times, and assign the jobs of the non-pooled classes to their tracks by a maximum flow. Finally, we fill the free intervals with the pooled classes. Each free interval costs at most one additional setup of length less than $\eta$, and since there are at most $3m$ free intervals, the total loss is at most $3m\eta$, i.e., $O(\eta)$ per machine on average. The remaining pooled jobs are scheduled at the end. In total, the schedule has length at most $1+16\eta$.

\paragraph{6. Scaling and search.}
In Section~\ref{numbers}, we round the input to integers of polynomial size and perform the binary search over $T$. Note that the test is not monotone in $T$: an infeasible guess may still pass. This does not matter, since a passing guess always yields a schedule of length at most $(1+16\eta)T$, and every feasible guess passes.

In short, Part~1 tells us \emph{what} to check for each class, the integer program of Part~3 checks it for all classes simultaneously, and Part~5 shows that free time can be concentrated so that the tiny classes can be inserted cheaply.

\subsection*{Principal notation}
The following table is meant for reference while reading. Each symbol is defined in the section where it is first used.
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$m,n,c; J_i$ & machines, jobs, nonempty classes; jobs of class $i$\\
$p_j,s_i$ & processing time and setup time\\
$P_h,F_a(h)$ & sum of $h$ largest job times (one class); truncated ready capacity\\
$R$ (Sections~\ref{forest}, \ref{recover}), $k$ & total raw track length and number of its blocks\\
$K,\eta,H,d,f,q,Q$ & accuracy parameter, reciprocal, horizon, slot and fine-cell lengths and their counts (Section~\ref{test})\\
$\pool,W,B$ & pooled classes, their total volume, number of slots reserved for them\\
$\st_i,U,k(U),l_i(U)$ & charged setup, pattern, number of runs, ready length in fine cells\\
$\grid,\rho,v_i(U)$ & geometric grid, round-down map, rounded track capacity\\
$x_{iU}$ & multiplicity of pattern $U$ for class $i$\\
$u,T$ (Section~\ref{numbers}) & original time unit for integer scaling; integer trial makespan\\
$r,\sigma,\Delta$ & shared and local row counts, maximum matrix coefficient\\
$\beta,W_0,R_{\max}$ (Section~\ref{solver}) & local right-hand side, bound on solution norm, capped move budget\\
\bottomrule
\end{tabular}
\end{center}

\section{From ready profiles to tracks}\label{tracks}
In this section, we fix one class and ask a simple question: given the times at which machines are set up for this class, can all of its jobs be scheduled without parallelization? We first answer this question by an inequality for each number $h$ of jobs (Lemma~\ref{profile}). We then show that the same inequalities can be checked on auxiliary objects called tracks, which no longer refer to individual machines (Lemma~\ref{levels}). The tracks are the objects that our integer program will later choose.

Throughout this section, we fix one class with setup time $s$ and list its processing times in nonincreasing order $p_1\ge\cdots\ge p_N$. For $0\le h\le N$, let
\[
 P_h=\sum_{j=1}^h p_j
\]
be the total processing time of the $h$ largest jobs. Time sets are finite unions of intervals, and we write $|U|$ for the total length of a time set $U$ and $x_+=\max(0,x)$.

\subsection{When do the jobs of a class fit?}
\paragraph{The ready profile.}
A machine is \emph{ready} for the class at time $t$ if the last setup that started on this machine before time $t$ is a setup of this class, and this setup is already completed at time $t$. In other words, the machine has been set up for the class and has not started a setup of another class since then. A ready machine may process jobs of the class or be idle. Let $a(t)$ be the number of machines that are ready for the class at time $t$. Recall that a schedule consists of finitely many setup and processing intervals. Hence $a(t)$ only changes at finitely many times, namely when a ready period of the class begins or ends. (This is no restriction: with positive setup times, a schedule of finite makespan can only contain finitely many setups anyway, and Corollary~\ref{few} shows that some optimal schedule has at most $mc+m$ setups even if setup times may be zero.) Let $t_0<t_1<\cdots<t_\mu$ be the times $0$ and $C_{\max}$ together with all times at which $a(t)$ changes, and let $I_b=[t_{b-1},t_b)$ for $b=1,\ldots,\mu$. Between two consecutive such times no machine becomes ready or stops being ready, so the number of ready machines is the same at every point of $I_b$; we denote this number by $a_b$ and the length of $I_b$ by $\ell_b$. Here $\mu$ is the number of pieces. We call the list $(a_b,\ell_b)_{b=1}^{\mu}$ the \emph{ready profile} of the class. It records, piece by piece, how many machines are ready and for how long.

For example, let $s=2$ and suppose that machine~1 holds the class during $[0,7)$ and machine~2 during $[4,10)$, as in Figure~\ref{fig:levels}. Machine~1 is ready during $[2,7)$ and machine~2 during $[6,10)$. The ready profile is $a=1$ on $[2,6)$, $a=2$ on $[6,7)$ and $a=1$ on $[7,10)$.

\paragraph{A necessary condition.}
Consider the $h$ largest jobs of the class. During interval $I_b$, they can be processed on at most $a_b$ machines, since only $a_b$ machines are ready, and on at most $h$ machines, since no job may be parallelized. Hence these jobs receive at most $\min(a_b,h)\,\ell_b$ units of processing during $I_b$. Summing over all intervals, the $h$ largest jobs receive at most
\begin{equation*}
 F_a(h):=\sum_{b=1}^{\mu}\min(a_b,h)\,\ell_b
\end{equation*}
units of processing in total. Thus $P_h\le F_a(h)$ is necessary for every $h$. Equivalently, $F_a(h)=\int\min\{a(t),h\}\,dt$, since $a(t)$ is a step function. Note that $F_a(N)$ for $N\ge m$ is simply the total ready time, while $F_a(1)$ is the length of the time during which at least one machine is ready.

In the example above, $F_a(1)=4+1+3=8$ and $F_a(2)=4+2+3=9$. Two jobs of lengths $8$ and $1$ satisfy $P_1=8\le8$ and $P_2=9\le9$. A single job of length $9$ violates $P_1\le F_a(1)$ and cannot be scheduled, although the total ready time is nine. Note that the intervals $I_b$ are not of a fixed size; they are determined by the times at which machines become ready or stop being ready. A single job may use ready time of different machines, as long as these times do not overlap. For instance, if machine~1 were ready during $[0,3)$ and machine~2 during $[3,6)$, then $a=1$ on $[0,6)$ and $F_a(1)=6$, so a single job of length $6$ fits by switching machines at time $3$.

\paragraph{The condition is also sufficient.}
The following lemma shows that these inequalities are all we need. Intuitively, there are only two reasons why jobs might not fit: there is not enough machine time in total, or some jobs are so long that they would have to run on several machines at once. Both obstacles are of the same form: some set of $h$ jobs needs more processing than it can receive, and a set of $h$ jobs can receive at most $F_a(h)$, no matter which jobs it contains. The largest demand of any $h$ jobs is $P_h$, so \eqref{cut} rules out every such obstacle. The max-flow min-cut theorem makes this precise: if no set of jobs forms a bottleneck, then a feasible assignment exists. It is an adaptation of the classical flow method for preemptive scheduling of Horn~\cite{horn}.

\begin{lemma}[Profile criterion]\label{profile}
The jobs of the class can be scheduled into the ready times of the machines without parallelization if and only if
\begin{equation}\label{cut}
 P_h\le F_a(h)\qquad\text{for all }1\le h\le N.
\end{equation}
In this case, such a schedule can be computed by one maximum flow computation followed by McNaughton's wrap-around rule.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.3cm,y=.8cm,>=stealth,
v/.style={draw=ink,circle,fill=ice,minimum size=7mm,inner sep=1pt,font=\small},
lab/.style={font=\scriptsize,fill=white,inner sep=1pt}]
\node[v] (s) at (0,1) {src};
\node[v] (j1) at (1,2) {$1$};
\node[v] (j2) at (1,1) {$2$};
\node[font=\small] at (1,.25) {$\vdots$};
\node[v] (jN) at (1,-.5) {$N$};
\node[v] (i1) at (2,2) {$I_1$};
\node[font=\small] at (2,1.1) {$\vdots$};
\node[v] (imu) at (2,0) {$I_\mu$};
\node[v] (t) at (3,1) {$t$};
\draw[->] (s)--node[lab,above left]{$p_1$}(j1);
\draw[->] (s)--node[lab,above]{$p_2$}(j2);
\draw[->] (s)--node[lab,below left]{$p_N$}(jN);
\foreach \j in {j1,j2,jN}{\draw[->,sea] (\j)--(i1);\draw[->,sea] (\j)--(imu);}
\node[lab] at (1.5,2.35) {$\ell_b$};
\draw[->] (i1)--node[lab,above right]{$a_1\ell_1$}(t);
\draw[->] (imu)--node[lab,below right]{$a_\mu\ell_\mu$}(t);
\end{tikzpicture}
\caption{The flow network of Lemma~\ref{profile}. A flow of $x$ units on the arc from job $j$ to interval $I_b$ means that job $j$ is processed for $x$ time units during $I_b$. The capacity $\ell_b$ of this arc prevents parallelization, and the capacity $a_b\ell_b$ of the arc to the sink bounds the available machine time.}
\label{fig:profileflow}
\end{figure}

\begin{proof}
\emph{Necessity.} This was shown above.

\emph{Sufficiency.} We build the network of Figure~\ref{fig:profileflow}. There is a source, a sink, one vertex for each job and one vertex for each interval $I_b$ of the ready profile. The source is connected to job $j$ by an arc of capacity $p_j$, job $j$ is connected to each interval $I_b$ by an arc of capacity $\ell_b$, and interval $I_b$ is connected to the sink by an arc of capacity $a_b\ell_b$. We show that every cut has capacity at least $\sum_jp_j$. Then, by the max-flow min-cut theorem, there is a flow saturating all source arcs, i.e., an assignment of processing amounts $x_{jb}$ of jobs to intervals with $\sum_bx_{jb}=p_j$, $x_{jb}\le\ell_b$ and $\sum_jx_{jb}\le a_b\ell_b$.

Consider a cut and let $S$ be the set of job vertices on the source side, with $h=|S|$. The cut contains the source arcs of all jobs outside $S$, with total capacity $\sum_{j\notin S}p_j$. For each interval $I_b$, either its vertex lies on the sink side, and then the cut contains the $h$ arcs from $S$ to $I_b$ with total capacity $h\ell_b$, or it lies on the source side, and then the cut contains its arc to the sink with capacity $a_b\ell_b$. Hence the cut has capacity at least
\[
 \sum_{j\notin S}p_j+\sum_b\min(h,a_b)\,\ell_b=\sum_{j\notin S}p_j+F_a(h)\ \ge\ \sum_{j\notin S}p_j+P_h\ \ge\ \sum_jp_j,
\]
where we used \eqref{cut} and that the $h$ jobs in $S$ have total processing time at most $P_h$. For $h=0$ the bound is trivial.

It remains to turn the amounts $x_{jb}$ into a schedule. Within each interval $I_b$, we use McNaughton's wrap-around rule~\cite{mc}: we fill the $a_b$ ready machines one after another from the left end of $I_b$, cutting a job at the right end of $I_b$ and continuing it at the left end on the next machine. A job that is cut receives a suffix of length $x$ on one machine and a prefix of length $y$ on the next one, where $x+y=x_{jb}\le\ell_b$. The suffix occupies $[t_b-x,t_b)$ and the prefix occupies $[t_{b-1},t_{b-1}+y)$, where $I_b=[t_{b-1},t_b)$. Since $x+y\le\ell_b=t_b-t_{b-1}$, we have $t_{b-1}+y\le t_b-x$, so the prefix ends before the suffix starts. Since every job satisfies $x_{jb}\le\ell_b$, it fills at most one full row and is therefore cut at most once. Hence no job is parallelized. For example, let $I_b=[0,4)$, $a_b=2$, and let three jobs receive the amounts $3,3,2$. Machine~1 processes the first job during $[0,3)$ and the second job during $[3,4)$; machine~2 continues the second job during $[0,2)$ and processes the third job during $[2,4)$. The second job runs during $[0,2)$ and $[3,4)$, which do not overlap.
\end{proof}

\subsection{Tracks}
Lemma~\ref{profile} still refers to the ready times of individual machines. Our integer program, however, should not decide on which machine a class is processed. We therefore introduce a more flexible notion.

A \emph{track} belongs to one class and consists of finitely many disjoint time intervals, called \emph{blocks}. Each block is a half-open interval of positive length that reserves one machine; it begins with a setup of the class, and the rest of the block is ready time. The \emph{ready length} of a track is the sum of $(b-s)_+$ over its blocks, where $b$ denotes the length of a block. Different blocks of a track never overlap in time, even if they are assigned to different machines, i.e., a track occupies at most one machine at any time. Different tracks of the same class may run at the same time. Blocks are first constructed without machine names and assigned to machines later. A track does not belong to a specific job. It is best thought of as a \emph{virtual machine} of the class: it provides ready time, and like a real machine it is never in two places at once, but it may move from one real machine to another. Several jobs may share a track, and one job may use several tracks at different times. Which jobs use which tracks is decided only at the very end, by Lemma~\ref{profile}.

Tracks are useful because a single track can move between machines. In Figure~\ref{fig:levels}, neither machine alone has eight units of ready time, but the jobs of lengths $8$ and $1$ fit. The two tracks shown below the machines, one with ready time $[2,10)$ and one with ready time $[6,7)$, describe this situation exactly. The first track uses machine~1 until time $7$ and machine~2 afterwards.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.02cm,y=.76cm]
\foreach \x in {0,...,10}{\draw[gray!35] (\x,0)--(\x,4.35);\node[below,font=\scriptsize] at (\x,0){\x};}
\foreach \y/\t in {3.75/Machine 1,2.9/Machine 2,1.3/Track 1,.45/Track 2}{\node[left,font=\small] at (0,{\y+.28}){\t};}
\drawbar{0}{2}{3.75}{amber}{$s$}\drawbar{2}{7}{3.75}{ice}{ready}
\drawbar{4}{6}{2.9}{amber}{$s$}\drawbar{6}{10}{2.9}{ice}{ready}
\drawbar{0}{2}{1.3}{amber}{$s$}\drawbar{2}{10}{1.3}{ice}{$v_1=8$}
\drawbar{4}{6}{.45}{amber}{$s$}\drawbar{6}{7}{.45}{ice}{$1$}
\end{tikzpicture}
\caption{A class with setup $s=2$. The machines hold the class during $[0,7)$ and $[4,10)$. Track~1 is the set of times at which at least one machine holds the class, and track~2 the set of times at which both do. Two jobs of lengths $8$ and $1$ fit, although neither machine has eight units of ready time.}
\label{fig:levels}
\end{figure}

The construction in Figure~\ref{fig:levels} works in general: track $r$ consists of the times at which at least $r$ machines hold the class. The following lemma shows that tracks lose nothing compared to machines, and that the condition of Lemma~\ref{profile} becomes a condition on the ready lengths of the tracks alone.

\begin{lemma}[Constructing and using tracks]\label{levels}
\begin{enumerate}[label=\textup{(\roman*)}]
\item From any feasible schedule, we can construct at most $m$ tracks for the class with ready lengths $v_1\ge v_2\ge\cdots\ge v_m$ such that $P_h\le\sum_{r=1}^hv_r$ for all $h$. At any time, the tracks occupy at most as many machines as the class occupies in the schedule.
\item Conversely, consider any tracks of the class whose blocks are assigned to machines without conflicts. If, for every $h$, the $h$ largest ready lengths of the tracks sum to at least $P_h$, then all jobs of the class can be scheduled in the ready times of these tracks.
\end{enumerate}
In both statements, missing ready lengths are taken to be zero.
\end{lemma}

In words: a class can be scheduled if and only if, for every $h$, its $h$ longest tracks are at least as long as its $h$ longest jobs.

\begin{proof}
(i) Let $b(t)$ be the number of machines that hold the class at time $t$, i.e., that are in a setup of the class or retain it, possibly while idle. For $r=1,\ldots,m$, the track $r$ consists of the maximal intervals of the set $\{t:b(t)\ge r\}$, where we drop all intervals of length at most $s$. Each remaining interval is a block; its first $s$ time units are its setup, and we write $A_r$ for the resulting ready set of track $r$. Since $\{t:b(t)\ge r+1\}\subseteq\{t:b(t)\ge r\}$, the ready sets are nested, $A_{r+1}\subseteq A_r$, up to finitely many endpoints. Hence their lengths $v_r=|A_r|$ are nonincreasing. By construction, at most $b(t)$ tracks are active at time $t$. We call the tracks constructed in this way the \emph{levels} of the class; they are used again in Section~\ref{exists}.

Now consider a time $t$ that is not one of the finitely many endpoints, and let $u_t$ be the number of machines processing the class at time $t$. Each of these machines has held the class throughout the preceding $s$ time units, because its setup precedes its processing. Thus $b(\tau)\ge u_t$ for all $\tau$ in the preceding $s$ time units, and therefore tracks $1,\ldots,u_t$ are all ready at time $t$. The $h$ largest jobs are processed on at most $\min(h,u_t)$ machines at time $t$, and $\min(h,u_t)\le\sum_{r=1}^h\mathbf 1_{A_r}(t)$. Integrating over $t$ gives $P_h\le\sum_{r=1}^h|A_r|=\sum_{r=1}^hv_r$.

(ii) Let $a(t)$ be the number of tracks that are ready at time $t$. Since the blocks are assigned to machines without conflicts, $a(t)$ machines are ready at time $t$. Any $h$ tracks provide at most $\min(a(t),h)$ ready machines at time $t$, because each track is ready on at most one machine at a time. Hence the $h$ largest ready lengths sum to at most $F_a(h)$. Together with the assumption, this gives $P_h\le F_a(h)$ for every $h$. Lemma~\ref{profile} completes the proof. This direction does not need the ready sets to be nested.
\end{proof}

Finally, we need a simple way to put blocks on machines.

\begin{lemma}[Assigning intervals to machines]\label{intervalassign}
Any finite collection of half-open intervals such that at most $m$ of them overlap at any time can be assigned to $m$ machines in polynomial time, without changing their endpoints.
\end{lemma}
\begin{proof}
Process the intervals in order of their start times. Before assigning an interval, release the machines of all intervals that have ended by its start time, and assign it to any free machine. If no machine were free, the interval and the $m$ intervals currently assigned would overlap at its start time, contradicting the assumption.
\end{proof}

\paragraph{Moving tracks.}
Lemma~\ref{levels}(ii) only uses the ready lengths of the tracks, not their positions in time. For the two jobs in Figure~\ref{fig:levels}, we need some track with at least eight units of ready time, and the two largest tracks must provide at least nine units together. Any rearrangement of the tracks that keeps these ready lengths, and finds free machines for all blocks, is therefore safe, even though the jobs may then be assigned differently. This freedom is what Section~\ref{forest} exploits.

\section{Concentrating the free time}\label{forest}
We now develop the construction used in Part~5 of the overview (Section~\ref{overview}): we show how to concentrate the free time of a schedule into few intervals. A block of length $b$ with setup $s$ provides $\pos{b-s}$ ready time. We call $b$ the \emph{raw length} of the block. If a track of raw length $R$ has $k$ blocks, its ready length is at least $R-ks$. Initially each block is longer than $s$, so the bound is exact. Later a short block may be left unused. Preserving $R$ without increasing $k$ therefore guarantees that the track retains at least its original ready length, even if some new blocks become too short for processing.

\paragraph{Idea.} In Section~\ref{recover}, the pooled classes are inserted into the free time of the schedule, and every free interval may cost one additional setup. If the free time were scattered over many short intervals, these setups would be too expensive. Lemma~\ref{compact} rearranges the blocks such that at most $3m$ free intervals remain, while every track keeps its raw length and does not get more blocks. To this end, we regard each track as a vertex and connect two tracks whenever a block of one is directly followed by a block of the other on some machine. A cycle in this graph allows us to shift length around the cycle: each track on the cycle gives some length at one of its blocks and receives the same amount at another one, while the distances between neighboring blocks on each machine stay the same. We shift until a block vanishes or two blocks of the same track touch and can be merged. When no cycle is left, the graph is a forest. Counting its edges shows that only few tracks consist of more than one block, and the blocks of the remaining tracks can be moved to collect the free time into few intervals.

\begin{lemma}[Concentrating free time]\label{compact}
Let $m\ge1$ and let $\kappa$ nonempty tracks be assigned to $m$ machines within a common horizon $[0,H_0)$. Assume that all blocks have positive length, blocks assigned to the same machine have disjoint interiors, and blocks of the same track have disjoint interiors even on different machines. We can change the block endpoints and their machine assignments within the same horizon such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the total number of blocks is at most $\kappa+m-1$ if $\kappa >0$;
\item at most $2m$ blocks belong to tracks that have more than one block;
\item the complement of the blocks on all machines consists of at most $3m$ free intervals of positive length.
\end{enumerate}
Throughout the construction, we preserve every track's total raw length, never increase its number of blocks, and preserve the two nonoverlap conditions. The construction uses a polynomial number of arithmetic operations in the number of initial blocks and machines. For rational endpoints it has polynomial bit complexity in the encoding of these endpoints and the machine count. Moreover, if the initial endpoints and $H_0$ are integer multiples of some $\delta>0$, the final endpoints are also multiples of $\delta$.
\end{lemma}

\begin{proof}
The case $\kappa =0$ is immediate: all $m$ machines are free throughout the horizon. Assume $\kappa >0$. We first reduce the number of blocks while keeping the raw length of each track fixed. Then we move the blocks of tracks with only one block to concentrate the free time.

\paragraph{Step 1: merge touching blocks of the same track.}
Suppose two positive-length blocks of the same track touch at time $t$, meaning that one ends at $t$ and the other starts at $t$. If they are on different machines, exchange their machine assignments for all blocks starting at or after $t$ on these two machines. Both machines have a block boundary at $t$, so no block is divided. The portions before $t$ are unchanged and the two exchanged portions remain feasible on their new machines. The two touching blocks now lie on the same machine and can be merged into a single block. If the blocks were already on the same machine, just merge them. This preserves all time intervals of other tracks (only their machine names may change) and preserves the union of time intervals of the merged track. Its number of blocks decreases by one and its raw length is unchanged.

We repeat this operation until any two distinct blocks of the same track have positive temporal separation. Every merge decreases the total block count. The following invariant will hold before each execution of Step 2: all remaining blocks have positive length; the nonoverlap conditions are satisfied; and consecutive blocks of each track, in time order, are separated by a strictly positive interval.

\paragraph{Step 2: construct a multigraph.}
The vertices are the $\kappa$ tracks. For each machine, list its blocks in increasing time order. For every pair of consecutive blocks on that machine, introduce an undirected edge between the vertices corresponding to the tracks of these blocks. The edge records the two specific incident blocks and the time interval between them; this interval can have length zero. Different pairs can give parallel edges. A pair of blocks of the same track gives a loop. A loop is a cycle of length one and two parallel edges give a cycle of length two. If the multigraph has no cycle, proceed to Step 5. Otherwise choose a cycle without repeated vertices (except for the closing vertex), allowing these cycles of length one and two.

\paragraph{Step 3: transfer length around the cycle.}
We orient the chosen cycle consistently. An edge directed from track $A$ to track $B$ means that the block of $A$ incident with this edge gives $\lambda$ units of its length to the incident block of $B$, for a common parameter $\lambda\ge0$. Let the left and right incident blocks on the corresponding machine be $[a,b)$ and $[c,e)$, with $b\le c$. If the left block is the giving block, replace $b,c$ by $b-\lambda,c-\lambda$; otherwise replace them by $b+\lambda,c+\lambda$. Thus the interval between these two blocks has unchanged length $c-b$. For a loop choose either of its incident blocks as the giving block. The following table summarizes the endpoint changes.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Block role and position & Endpoint & Change\\
\midrule
Giving block on the left & right & $-\lambda$\\
Receiving block on the right & left & $-\lambda$\\
Giving block on the right & left & $+\lambda$\\
Receiving block on the left & right & $+\lambda$\\
\bottomrule
\end{tabular}
\end{center}
The endpoint changes are performed for all cycle edges simultaneously. An endpoint of a block is incident with at most one edge of the multigraph, because it can have at most one neighbor on that side on its machine. Hence each endpoint changes at rate $0$, $+1$ or $-1$ as a function of $\lambda$. Every interval between consecutive blocks on a machine keeps its length, whether its edge is on the cycle or not. The first left endpoint and the last right endpoint on each machine also remain fixed. In particular, as long as all block lengths are nonnegative, the machine orders and the horizon constraints remain valid.

Each vertex of the cycle has exactly one incoming and one outgoing edge, including in the case of a loop. Consequently each participating track loses $\lambda$ units through one endpoint and gains $\lambda$ units through another endpoint. If these endpoints belong to the same block, its length stays constant (it translates); otherwise the giving block shrinks and the receiving block grows. All tracks retain their total raw length.

At least one block shrinks. To see this, choose a machine on which a cycle edge occurs, and consider its leftmost cycle edge. The block immediately to the left of that edge has a moving right endpoint and a fixed left endpoint, so its length changes by $\lambda$ or $-\lambda$. Since all track lengths, and hence the sum of all block lengths, are constant, some block must shrink.

\paragraph{Step 4: choose the first event and restore the invariant.}
There are two kinds of distances that can decrease during the movement:
\begin{itemize}
\item the length of a block, which decreases at rate one if that block is shrinking;
\item the distance between the end of one block and the beginning of the next block of the same track in its current time order.
\end{itemize}
For the second kind, the only endpoint movements that can decrease the distance are moving the earlier block's right endpoint to the right or moving the later block's left endpoint to the left. Both are outward movements. A participating track has exactly one outward movement, so these two movements cannot occur together. The distance therefore decreases at rate at most one. Since all endpoint velocities are integers, every decreasing distance of either kind decreases at rate exactly one.

Let $\lambda^*$ be the smallest of the initial values of all decreasing distances of these two kinds. There is at least one such distance because some block shrinks. The invariant of Step 1 makes every candidate distance strictly positive, so $\lambda^*>0$. For $0\le\lambda<\lambda^*$, every block has positive length and every pair of consecutive blocks of a track remains strictly separated. These conditions also imply separation of nonconsecutive blocks of the track. At $\lambda=\lambda^*$, all lengths and separations are nonnegative, and at least one shrinking block has length zero or at least one pair of blocks of a track touches. No machine conflict or track overlap is introduced.

We set $\lambda=\lambda^*$, delete every block of length zero and then repeat Step~1 to merge \emph{all} touching blocks of the same track before rebuilding the multigraph. This is necessary even when a block was deleted: a block disappearance and a contact may occur simultaneously. Each deletion or merge preserves the raw length of every track, and at least one deletion or merge occurs. No track becomes empty because its total raw length is positive and preserved. The invariant is restored.

If the endpoints belong to $\delta\mathbb Z$, every candidate distance and hence $\lambda^*$ is a multiple of $\delta$. All changed endpoints remain in $\delta\mathbb Z$. Deletions, suffix exchanges and merges do not introduce new endpoint values. Thus all iterations preserve the grid. The number of iterations is at most the initial total number of blocks, because each reduces that number by at least one. Building the multigraph, detecting a cycle, sorting the blocks by machine and by track, computing the minimum distance, and merging contacts all take polynomial time in the number of blocks and machines.

\paragraph{Step 5: count blocks and collect free time.}
Let $b$ denote the number of remaining blocks, $m'$ the number of machines containing a block, and $k_r\ge1$ the number of blocks of track $r$ for $1\le r\le \kappa$. A machine with $z>0$ blocks contributes exactly $z-1$ edges to the multigraph. Therefore the multigraph contains $b-m'$ edges. It is now a forest (a graph without cycles), with $\kappa$ vertices and thus at most $\kappa -1$ edges. Hence
\[
 b\le \kappa+m'-1\le \kappa+m-1,\qquad
 \sum_{r=1}^{\kappa}(k_r-1)=b-\kappa\le m-1.
\]
The first inequality proves (i). For each $k_r\ge2$ we have $k_r\le2(k_r-1)$, so the number $b_{\mathrm{rep}}$ of blocks belonging to tracks with at least two blocks satisfies
\[
 b_{\mathrm{rep}}=\sum_{r:k_r\ge2} k_r
 \le2\sum_{r:k_r\ge2}(k_r-1)\le2(m-1).
\]
This proves (ii).

We keep these $b_{\mathrm{rep}}$ blocks fixed. On machine $a$, if there are $z_a$ fixed blocks, they divide the horizon into $z_a+1$ intervals before, between and after them, possibly of zero length. Every other block on that machine lies wholly within one of these intervals. In each interval move these other blocks to its left endpoint, consecutively and in their original order, leaving all unused space at its right end. Their total length does not exceed the length of the interval, because they originally fit there. Each moved block is the sole block of its track in the entire horizon; it therefore cannot overlap another block of its own track. This operation preserves the raw lengths and machine feasibility, and leaves at most one positive-length gap per interval. Thus the total number of gaps is at most $\sum_{a=1}^m(z_a+1)=b_{\mathrm{rep}}+m\le3m-2$, which implies (iii). The grid is preserved because the new left endpoints are obtained by adding block lengths to the fixed interval's left endpoint.

For rational endpoints, all operations above consist of comparisons, additions and subtractions. Their common denominator divides the product of the original endpoint denominators (including the horizon); this product has polynomial bit length in the input. All actual endpoints are bounded by $H_0$, and the distances used by the algorithm are bounded by $H_0$ as well. This proves polynomial bit complexity. The construction does not use any job processing times or setup times.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.07cm,y=.75cm]
\foreach \x in {0,...,10}{\draw[gray!35] (\x,0)--(\x,5.6);\node[below,font=\scriptsize] at (\x,0){\x};}
\foreach \y/\t in {5/1,4.2/2,3/1,2.2/2,1/1,.2/2}{\node[left,font=\small] at (0,{\y+.28}){$M_{\t}$};}
\drawbar{0}{3}{5}{ice}{$A$}\drawbar{3}{5}{5}{amber}{$B$}
\drawbar{6}{8}{4.2}{ice}{$A$}\drawbar{8}{10}{4.2}{amber}{$B$}
\drawbar{0}{5}{3}{ice}{$A$}
\drawbar{6}{10}{2.2}{amber}{$B$}
\drawbar{0}{5}{1}{ice}{$A$}
\drawbar{0}{4}{.2}{amber}{$B$}
\node[right,font=\small] at (10.15,5.07){Initial};
\node[right,font=\small] at (10.15,3.07){$\lambda=2$};
\node[right,font=\small] at (10.15,1.07){Collected};
\end{tikzpicture}
\caption{Two parallel graph edges. On machine 1, $B$ gives time to $A$. On machine 2, $A$ gives time to $B$. The second block of $A$ and the first block of $B$ disappear at $\lambda=2$. The sole remaining block of $B$ can then slide to the left. No setup has been committed yet.}
\label{fig:cycle}
\end{figure}

\paragraph{Example of the cycle movement.}
Figure~\ref{fig:cycle} shows a cycle consisting of two parallel edges. Initially $A$ has raw length $3+2=5$ and $B$ has raw length $2+2=4$. The transfer on machine 1 increases the first block of $A$ by $\lambda$ and decreases that of $B$ by $\lambda$; the transfer on machine 2 decreases the second block of $A$ and increases that of $B$ by the same amount. At $\lambda^*=2$ the two giving blocks vanish, so both tracks have only one block. Their raw lengths remain five and four, respectively. Moving the remaining block of $B$ to the beginning of machine 2 is safe because $B$ now has no other block.

\paragraph{A simultaneous event.}
Consider three machines and two tracks, with blocks $B[0,2)$, $A[2,3)$, $B[3,5)$ on machine 1, blocks $A[0,1)$, $A[4,10)$ on machine 2, and block $B[6,9)$ on machine 3. The two consecutive blocks on machine 2 define a loop at $A$. Let the earlier block give length to the later block. The first event is at $\lambda^*=1$: the earlier block vanishes and the later block becomes $[3,10)$, touching the block $A[2,3)$ of machine 1. We must both delete the vanished block and merge the touching blocks. A suffix exchange at time 3 puts the two remaining blocks of $A$ together on one machine. This example explains why Step 4 always restores positive separation, even when a block has already been deleted.

\paragraph{Only consecutive boundaries are moved.}
A shift between distant blocks can translate intervening blocks on two machines towards one another. For example, take $A,X,B$ on both machines with intervals $[0,4),[6,8),[8,14)$ and $[5,9),[9,11),[15,18)$. Grow the first $A$ and the second $B$ by $\lambda$, shrink the other two by $\lambda$, and keep the gaps fixed. The $X$ blocks touch at $\lambda=1/2$. This shift would lose the grid. The graph of Lemma~\ref{compact} prevents this.

\begin{corollary}\label{few}
Every feasible schedule has a schedule of the same or smaller makespan with at most $mc+m$ setups.
\end{corollary}
\begin{proof}
We apply Lemma~\ref{levels}(i) to each class. The combined reservation count never exceeds $m$, so Lemma~\ref{intervalassign} puts the at most $mc$ tracks on the machines, and we then apply Lemma~\ref{compact}. Each track keeps at least its initial ready length by the raw length calculation at the start of this section. Thus, for any $h$, selecting the tracks having the $h$ largest \emph{old} ready lengths yields at least their old sum, and the $h$ largest \emph{new} lengths dominate even that sum. New blocks that are too short for processing are left unused. Charge one setup per remaining block and apply Lemma~\ref{levels}(ii) and the flow construction to assign jobs.
\end{proof}

\paragraph{Existence of a minimum.}
Consider a sequence of feasible schedules whose makespans converge to the infimum. By Corollary~\ref{few}, each of these schedules can be represented by at most $mc+m$ reservations. We may restrict all endpoints to a common bounded horizon containing the sequence (for example one more than a feasible upper bound). There are finitely many choices of the class orders and numbers of reservations on the machines. For each choice, the endpoints subject to their order and the setup duration constraints form a compact polytope. We pass to a subsequence with a fixed choice and convergent endpoints. Changing a ready interval endpoint by $x$ changes $F_a(h)$ by at most $|x|$; summing this bound over the finitely many endpoints establishes continuity. Thus \eqref{cut} holds in the limit for every class and every prefix. Finally, we discard ready intervals of length zero and reconstruct the jobs by a flow.

\section{The trial makespan and the integer program}\label{test}
This section implements Parts~2 and~3 of the overview (Section~\ref{overview}): we discretize time, classify the classes and state the integer program. As before, $K=\ceil{24/\varepsilon}$ and $\eta=1/K$. We divide all times by the guess $T>0$. We continue to write $p_j,s_i$ for the normalized times in this and the next two sections. We reject the guess if some $p_j+s_{i(j)}>1$ or if $\sum_jp_j+\sum_i s_i>m$. These tests are necessary since every class needs a setup and no job can begin before its first setup is complete.

\paragraph{Idea.} By Lemma~\ref{levels}, the guess is feasible if we can place, for every class, tracks whose ready lengths dominate the job lengths, using at most $m$ machines at any time. Tracks with arbitrary endpoints cannot be enumerated, so we round them to slots of length $d=\eta^2$ and describe each track by its pattern, the set of slots it occupies. The integer program chooses how many tracks of each class use each pattern. Its constraints say that no slot is used by more than $m$ tracks~\eqref{mach}, that enough free slots remain for the pooled classes~\eqref{space}, and that every class receives enough ready length for its longest jobs~\eqref{work}. Sections~\ref{exists} and~\ref{recover} show that this test is correct in both directions, up to a factor $1+O(\eta)$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Meaning\\
\midrule
$H$ & $1+4\eta$ & length of the initial extended horizon\\
$d$ & $\eta^2$ & length of a slot\\
$f$ & $\eta^3$ & length of a fine cell\\
$q$ & $H/d=K^2+4K$ & number of slots\\
$Q$ & $H/f=K^3+4K^2$ & number of fine cells\\
\bottomrule
\end{tabular}
\end{center}
Each slot contains exactly $K$ fine cells. With $p_{i,1}=\max_{j\in J_i}p_j$, separate the classes as follows.
\begin{itemize}
\item A \emph{large-setup class} has $s_i\ge\eta$; for such a class we use the setup charge $\st_i=d\ceil{s_i/d}$.
\item A \emph{small-setup class with a long job} has $s_i<\eta$ and $p_{i,1}\ge\eta$; for such a class we use the setup charge $\st_i=f\fl{s_i/f}$. A window of length $f$ will restore any missing setup time.
\item A \emph{pooled class} has $s_i<\eta$ and $p_{i,1}<\eta$. Denote their set by $\pool$. Reserve a total of at least $B$ empty machine slots, where
\[
 W=\sum_{i\in\pool}\left(s_i+\sum_{j\in J_i}p_j\right),\qquad B=\fl{W/d}.
\]
\end{itemize}
The first two groups are the \emph{retained classes}. We keep \emph{all} jobs of each retained class, including the short ones. No class is divided between the integer program and the pool.

\paragraph{Remark on geometric bands.}
A typical band selection rule seeks one of $K$ disjoint bands $[\eta^{4+2i},\eta^{2+2i})$, $0\le i<K$, whose total job and setup volume is at most $\eta m$. This can force an exponentially fine time grid. For example, on one machine take $K-1$ singleton classes indexed by $i=0,\ldots,K-2$, each with a job of length $\eta$ and setup $\eta^{4+2i}$. Their serial length is at most $1-\eta+\eta^4/(1-\eta^2)<1$. Each occupied band has class volume greater than $\eta$, so only the last band passes. Its upper endpoint is $\delta=\eta^{2K}$. A fine grid of cell length $\eta^3\delta$ would contain $(1+4\eta)K^{2K+3}$ cells in the extended horizon, although the instance has polynomial bit length in $K$. Our fixed grid avoids this dependence.

\subsection{One column describes a track}
For retained class $i$, a pattern $U$ is a nonempty subset of the $q$ slots. A pattern is a configuration for one track (rather than for one machine), specifying exactly the slots in which the track reserves a machine. Its maximal runs of consecutive slots are its blocks. We only keep patterns in which every block is longer than $\st_i$. Denote this family by $\slots_i$. If $k(U)$ is the number of runs, the ready length in fine cells is the integer
\[
 l_i(U)=\frac{d|U|-\st_i k(U)}{f}.
\]
Here $|U|$ counts slots. A pattern can use different machines in different runs. A pattern with no surviving run is omitted.

To shorten the list of tests, form a set $\grid$ of integers starting with $0,1$. After $a\ge1$ append $\min\{Q,\fl{(1+\eta)a}+1\}$ until reaching $Q$. Let $\rho(l)=\max\{a\in\grid:a\le l\}$ be the largest grid value not exceeding $l$. For every integer $0\le l\le Q$,
\begin{equation}\label{geom}
 l/(1+\eta)\le \rho(l)\le l,\qquad |\grid|=O(K\log(2K)).
\end{equation}
The first inequality holds since every integer smaller than the successor of $a$ in $\grid$ is at most $(1+\eta)a$. Except possibly for the last step the values grow by a factor greater than $1+\eta$. We write $v_i(U)=\rho(l_i(U))$ for the rounded ready length of a pattern.

\begin{lemma}[Testing the largest sums]\label{tails}
Let $p$ and $v$ be two lists of nonnegative lengths, padded with zeros to the same size, each sorted in decreasing order. Suppose all entries of $v$ lie in $\grid$. Then
\[
 \sum_{j=1}^h p_j\le\sum_{j=1}^h v_j\quad\text{for all }h
 \quad\Longleftrightarrow\quad
 \sum_j\pos{p_j-t}\le\sum_j\pos{v_j-t}\quad\text{for }t\in\grid .
\]
\end{lemma}
\begin{proof}
For any decreasing list $w$, set $E_w(t)=\sum_j\pos{w_j-t}$. It is the maximum over $h$, including zero, of $\sum_{j\le h}w_j-ht$. One maximizing prefix contains just the entries above $t$. This proves the forward direction. Conversely, for a given $h\ge1$ take $t=v_h$. Then
\[
 \sum_{j\le h}p_j\le ht+E_p(t)\le ht+E_v(t)=\sum_{j\le h}v_j .
\]
The equality also holds for ties and for $t=0$.
\end{proof}

\paragraph{Example.}
Consider job lengths $(5,4,2)$ and track capacities $(6,3,2)$. Their first two sums both equal nine and their totals both equal eleven. At $t=3$ the excesses are $2+1$ and $3$. Replacing the jobs by $(5,5,1)$ keeps the total but raises the excess to four. The test at $t=3$ detects the failure.

\subsection{The full system}
Let $x_{iU}$ be the nonnegative integer number of copies of pattern $U$ chosen for class $i$. These sums only range over retained classes. The first family limits occupancy to at most $m$ machines in each slot. The second reserves a total of at least $B$ machine slots for the pooled classes, without specifying their positions. The third preserves all necessary processing demands of each retained class in fine-cell units. In the first two inequalities occupied slots include setup time.
\begin{align}
 \sum_i\sum_{U\ni b}x_{iU}&\le m &&(b=1,\ldots,q),\label{mach}\\
 \sum_i\sum_{U\in\slots_i}|U|x_{iU}&\le mq-B,\label{space}\\
 \sum_{U\in\slots_i}\pos{v_i(U)-t}x_{iU}
 &\ge\ceil{\sum_{j\in J_i}\pos{p_j/f-t}}
 &&(i\notin\pool,\ t\in\grid).\label{work}
\end{align}
The ceiling in \eqref{work} is taken once after summation. It is exact because the left side is integral. By Lemma~\ref{tails} these tests imply every required prefix bound, with rounded track lengths in place of exact ones. Each class contributes a separate group of variables with $|\grid|$ local constraints. Only \eqref{mach} and \eqref{space} couple the groups. We accept a trial if the preliminary tests pass and this integer system is feasible. A feasible trial must be accepted (Section~\ref{exists}); an accepted trial may itself be infeasible but yields a schedule of length at most $(1+16\eta)T$ (Section~\ref{recover}). The search in Section~\ref{numbers} deliberately does not assume monotonicity of this relaxed test.

\subsection{Worked example: choosing patterns}\label{patternexample}
Let $K=24$. To avoid long decimals, measure time in \emph{slots} throughout this example. The trial horizon is 576 slots, the extended horizon is 672, one fine cell is $1/24$ of a slot, and the threshold for both setups and jobs is 24 slots, and let $\alpha=1/48$.
\begin{center}
\begin{tabular}{@{}ccll@{}}
\toprule
Class & Setup & Job lengths & Treatment\\
\midrule
$A$ & $48$ & $260,\ 120$ & large setup\\
$B$ & $12+\alpha$ & $240,\ 18$ & small setup with a long job\\
$C$ & $8$ & eighteen jobs of length $20$ & pooled\\
\bottomrule
\end{tabular}
\end{center}
First check feasibility at the trial horizon. Machine 1 processes the longer job of $A$ and then the longer job of $B$, including both setups, finishing at $560+\alpha$. Machine 2 processes the other jobs of $A$ and $B$, then all of $C$, finishing at $566+\alpha$.

\paragraph{A possible integer solution.}
We use two tracks of $A$ with intervals $[0,320)$ and $[0,192)$ and one track of $B$ with intervals $[320,460)$ and $[474,638)$. We may choose this solution independently of the original schedule. The setup charge for $B$ is 12. The two ready lengths of $A$ are 272 and 144, and the ready length of $B$ is $140+164-2\cdot12=280$. The geometric grid rounds these three lengths to $6435/24$, $3341/24$ and $6704/24$ slots, respectively. The largest capacity of $A$ exceeds 260 and the sum exceeds 380. The capacity of $B$ exceeds 258. These comparisons verify \eqref{work} by Lemma~\ref{tails}. The pooled volume is $8+18\cdot20=368$. The free volume is $2\cdot672-320-192-304=528$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.018cm,y=1cm]
\foreach \x in {0,192,320,460,474,638,672}{\draw[gray!45] (\x,0)--(\x,2);}
\foreach \x in {0,320,460,672}{\node[above,font=\scriptsize] at (\x,2){\x};}
\foreach \x in {0,192,474,638}{\node[below,font=\scriptsize] at (\x,0){\x};}
\node[left] at (0,1.58){$M_1$};\node[left] at (0,.43){$M_2$};
\drawbar{0}{320}{1.3}{ice}{$A_1$}
\drawbar{320}{460}{1.3}{amber}{$B_1$}
\drawbar{460}{672}{1.3}{gray!10}{212 free}
\drawbar{0}{192}{.15}{ice}{$A_2$}
\drawbar{192}{474}{.15}{gray!10}{282 free}
\drawbar{474}{638}{.15}{amber}{$B_1$}
\drawbar{638}{672}{.15}{gray!10}{34}
\end{tikzpicture}
\caption{A raw assignment before inserting the windows. The two disjoint blocks of $B_1$ share one track. The tracks of $A$ can run together.}
\label{fig:rawexample}
\end{figure}

\section{Feasible guesses pass the test}\label{exists}
This section carries out Part~4 of the overview: we show that every feasible guess passes the test. Assume the original jobs fit by time one. We stretch every time coordinate, including all setup and processing times, by the factor $H=1+4\eta$. We will preserve enough of this enlarged work to pay for all losses. In this section $P_h$ denotes a prefix sum of the \emph{unstretched} jobs of the class under consideration.

\paragraph{Idea.} Starting from a schedule of length one, we build the tracks of every class by Lemma~\ref{levels} and round them to the slot grid. Rounding can shorten tracks, which is why we first stretch the schedule by $H=1+4\eta$: the additional $4\eta$-fraction of every setup and every job is a budget that pays for the rounding losses. For a large-setup class, every block is rounded on its own; its endpoints move by at most a few slots, i.e., by $O(\eta^2)$, and this is paid by the stretched part $4\eta s_i\ge4\eta^2$ of its setup. For a small-setup class with a long job, this is not possible, since its setups may be arbitrarily short. Instead, all tracks of the class are rounded together such that every prefix of tracks loses at most one slot in total (Lemma~\ref{prefix}), and this loss is paid by the stretched part of the long job. Finally, we check that enough free time remains for the pooled classes.

\subsection{Large setups pay for rounding their own endpoints}
Consider a stretched reservation $[a,b)$ of a large-setup class $i$. Its setup ends at $\tau=a+Hs_i$. Ignore reservations with no processing: they contribute no demand to any prefix and deleting them only frees machine time. Define
\[
 t_L=d\fl{(\tau-d)/d},\qquad t_R=d\fl{b/d}.
\]
We replace the reservation by $[t_L-\st_i,t_R)$ with ready suffix $[t_L,t_R)$. The following two inclusions serve different purposes.
\begin{align*}
 [t_L-\st_i,t_R)&\subseteq[a,b),\\
 [\tau-d,b-d)&\subseteq[t_L,t_R).
\end{align*}
For the first, $t_R\le b$ and
\[
 t_L-\st_i\ge \tau-2d-s_i-d
            =a+4\eta s_i-3d\ge a,
\]
because $s_i\ge\eta$ and $d=\eta^2$. For the second, $t_L\le \tau-d$ and $t_R\ge b-d$. Thus reservations take no new space on their machines. Translating all stretched processing of this class to the left by the \emph{same} $d$ fits the new suffixes and preserves the absence of overlapping pieces of a job. There is no negative starting time.

We now apply Lemma~\ref{levels}(i) to these grid reservations with setup $\st_i$. The endpoints of the levels are slot boundaries. They form admissible patterns whose unrounded ready lengths have first $h$ sums at least $H P_h$. Their total overlap never increased. Let $c_b$ be the remaining machine count in slot $b$. It is a nonnegative integer, constant throughout the slot.

\subsection{Rounding the other retained classes together}
For each small-setup class with a long job, use Lemma~\ref{levels}(i) on its stretched reservations with setup $s_i^{+}=Hs_i$. In particular, discard runs of length at most $s_i^{+}$ \emph{before} the rounding below. Denote the union of surviving raw intervals of level $r$ by $U_{ir}$, the number of its runs by $N_{ir}$ and its length by $a_{ir}$. The ready length is exactly $a_{ir}-s_i^{+}N_{ir}$.

We mark the stretched processing of the pooled classes and one stretched setup for each such class. The marks have total volume $HW$, with simultaneous marks counted separately. In each slot $b$ the marks together with the level sets have total volume at most $dc_b$. This follows from the pointwise bounds on reservations. The levels of each class take no more space than before, and the large-setup reservations stayed inside the original ones.

\paragraph{Example of the gain.}
Suppose three level lengths measured in slots are $5.8,3.8,1.8$. Rounding separately down gives nine slots. The last prefix must receive at least $\lfloor11.4\rfloor=11$ slots with the chain. For instance, the counts $5,4,2$ obey all prefix bounds. This illustrates the numerical gain; the particular counts attainable in an instance depend on the actual slot intersections and capacities. The following lemma guarantees some suitable integral counts that also respect those restrictions.

\begin{lemma}[Simultaneous prefix rounding]\label{prefix}
Let the horizon consist of slots $I_b=[(b-1)d,bd)$ for $1\le b\le q$, with $d>0$. For each class $i$ under consideration, let $\nu_i$ be its number of levels, and for $1\le r\le \nu_i$ let $U_{ir}$ be a union of $N_{ir}$ disjoint maximal intervals, of total time length $a_{ir}$. Let $c_b$ be a nonnegative integer capacity for slot $b$. Suppose additionally that the pooled reservations contribute volume $y_b\ge0$ within slot $b$, and that
\[
 \sum_{i,r}|U_{ir}\cap I_b|+y_b\le dc_b\quad(1\le b\le q),\qquad
 \sum_{b=1}^q y_b\ge dB,
\]
where $B$ is a nonnegative integer. Then there are slot sets $V_{ir}\subseteq\{1,\ldots,q\}$ and nonnegative integers $g_b$ with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b\in V_{ir}$ then $|U_{ir}\cap I_b|>0$; if $|U_{ir}\cap I_b|=d$ then $b\in V_{ir}$.
\item Each $V_{ir}$ has at most $N_{ir}$ runs (maximal sequences of consecutive slot indices).
\item For every class $i$ and every $1\le h\le\nu_i$,
\begin{equation}\label{cum}
 \sum_{r=1}^h |V_{ir}|\ge\fl{\sum_{r=1}^h a_{ir}/d}.
\end{equation}
\item The $g_b$ represent the reserved pool slots, with multiplicities: $\sum_b g_b=B$ and $\sum_{i,r}\mathbf1_{\{b\in V_{ir}\}}+g_b\le c_b$ for every $b$.
\end{enumerate}
For rational input these sets and integers can be found by a polynomial-time flow computation. The slot sets obtained here need not yet be admissible patterns; the subsequent deletion operation in Section~\ref{shortdelete} ensures admissibility.
\end{lemma}

\begin{proof}
We construct a network with integer lower and upper bounds on its arcs. First we describe a feasible fractional circulation (a flow with equal inflow and outflow at every vertex). Then we use integrality to obtain the desired slot sets.

\paragraph{Step 1: a fractional slot assignment.}
We measure time in units of one slot. Let $z_{irb}=|U_{ir}\cap I_b|/d$. This number is between zero and one because each level is a set of times and cannot use a slot more than once. Also, $\sum_b z_{irb}=a_{ir}/d$ because the slots partition the horizon.

The available pool fractions are $y_b/d$. As their sum is at least $B$, we may choose numbers $\gamma_b$ with $0\le\gamma_b\le y_b/d$ and $\sum_b\gamma_b=B$. For example, visit the slots in order and take the smaller of $y_b/d$ and the amount still needed. The slot capacity assumption gives
\[
 \sum_{i,r}z_{irb}+\gamma_b\le c_b
 \qquad(1\le b\le q).
\]
These numbers satisfy the capacity requirements but can be fractional. Rounding them independently might lose nearly one slot for each level, which would be too much. We next round them subject to bounds on cumulative sums.

\paragraph{Step 2: a network with bounds on cumulative sums.}
For each class $i$ and each $h\in\{1,\ldots,\nu_i\}$, let $A_{ih}=\sum_{r=1}^h a_{ir}/d$; put $A_{i0}=0$. Introduce a source vertex $S$, a sink vertex $D_0$, one vertex $b$ per slot, one pool vertex $P$, and one vertex $w_{ih}$ per level of each class. Figure~\ref{fig:chain} illustrates one class chain. The arcs and their lower and upper bounds are:
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each $i$, form a directed chain from $S$ to $w_{i,\nu_i},w_{i,\nu_i-1},\ldots,w_{i1}$. On the unique chain arc entering $w_{ih}$ impose the bounds $[\fl{A_{ih}},\ceil{A_{ih}}]$.
\item From $w_{ih}$ to the vertex of slot $b$ add an arc with bounds $[1,1]$ if $z_{ihb}=1$, with bounds $[0,1]$ if $0<z_{ihb}<1$, and no arc if $z_{ihb}=0$.
\item From $S$ to $P$ impose bounds $[B,B]$, and from $P$ to each slot $b$ impose $[0,c_b]$.
\item From each slot $b$ to $D_0$ impose bounds $[0,c_b]$. From $D_0$ back to $S$ impose bounds $[0,m_0]$, where $m_0=\sum_b c_b$.
\end{enumerate}
The chain makes the amount assigned to all levels $1,\ldots,h$ pass through a single arc, so that one lower bound controls their combined count.

We now verify a fractional circulation explicitly. Send $A_{ih}$ on the chain arc entering $w_{ih}$, $z_{ihb}$ on the level-to-slot arc, $B$ from $S$ to $P$, and $\gamma_b$ from $P$ to slot $b$. Send $\sum_{i,r}z_{irb}+\gamma_b$ from slot $b$ to $D_0$ and the total of these values on the return arc. At each level vertex, conservation holds since
\[
 A_{ih}=A_{i,h-1}+a_{ih}/d
       =A_{i,h-1}+\sum_b z_{ihb}.
\]
At $w_{i1}$ there is no further chain arc and $A_{i0}=0$. Conservation at the pool, slot, source and sink vertices holds by the choice of these flows. The chain bounds contain $A_{ih}$, the level-to-slot bounds contain $z_{ihb}$, and the slot capacity inequality from Step 1 gives the slot and return arc bounds. Therefore the fractional circulation is feasible.

\paragraph{Step 3: obtain an integral circulation.}
All arc bounds are integers. For completeness, we recall the standard reduction to maximum flow~\cite{amo}. Write $\ell^-(e),\ell^+(e)$ for the lower and upper bound of an arc $e$, and replace its flow $\varphi(e)$ by $\varphi'(e)=\varphi(e)-\ell^-(e)$. The new capacity is $\ell^+(e)-\ell^-(e)$, and conservation at a vertex $v$ becomes
\[
 \sum_{e\text{ out of }v} \varphi'(e)-\sum_{e\text{ into }v} \varphi'(e)
 = b(v):=\sum_{e\text{ into }v}\ell^-(e)-\sum_{e\text{ out of }v}\ell^-(e).
\]
Introduce an additional source connected to all vertices with $b(v)>0$ by arcs of capacity $b(v)$, and an additional sink connected from all vertices with $b(v)<0$ by arcs of capacity $-b(v)$. The sum of the positive imbalances equals the sum of the absolute negative imbalances, since each original arc contributes once to each sign in the sum of all $b(v)$. A flow saturating the additional source arcs exists by the fractional circulation constructed in Step 2. Because all new capacities are integral, the maximum-flow integrality theorem supplies an integral flow saturating those arcs and the additional sink arcs. Restoring the lower bounds gives an integral circulation in the original network.

\paragraph{Step 4: interpret the integral circulation.}
For each $i,r$, put $b\in V_{ir}$ precisely when the level-to-slot arc $w_{ir}\to b$ carries one unit. Let $g_b$ be the flow on $P\to b$. The bounds in (b) ensure (i). Flow conservation on the class chain implies that the flow on the arc entering $w_{ih}$ equals $\sum_{r=1}^h|V_{ir}|$: sum the flow-conservation equations at vertices $w_{i1},\ldots,w_{ih}$, so that the internal chain flows cancel. The lower bound of this arc proves (iii); the corresponding upper bound gives $\sum_{r=1}^h|V_{ir}|\le\ceil{A_{ih}}$. Finally, the arc entering $P$ carries exactly $B$, so $\sum_b g_b=B$, and each slot-to-sink arc has capacity $c_b$. This proves (iv).

\paragraph{Step 5: bound the number of runs.}
We fix one level $U_{ir}$. For each of its original maximal intervals $J$, consider the consecutive slot indices whose slots meet $J$ in positive length. Every slot strictly between the first and last of these indices is fully contained in $J$ up to endpoints and hence is selected by (i). Only the first and last slot can be omitted. Therefore the selected indices among the slots meeting $J$ form one consecutive set or the empty set, including when $J$ meets only one or two slots.

By (i), every selected slot meets at least one original interval in positive length. Hence $V_{ir}$ is the union, over all $N_{ir}$ original intervals $J$, of their consecutive selected sets. Two such sets may share a slot or merge, but their union cannot have more connected components (runs) than the number of nonempty sets. This proves (ii), even if a slot meets several original intervals. All network sizes and arithmetic are polynomial in the explicitly given interval and slot data.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.38cm,y=.95cm,>=stealth,
v/.style={draw=ink,circle,fill=ice,minimum size=7.5mm,inner sep=1pt,font=\small},
lab/.style={font=\scriptsize,fill=white,inner sep=1pt}]
\node[v] (source) at (0,1.5) {$\mathrm{src}$};
\node[v] (w3) at (2,1.5) {$w_3$};
\node[v] (w2) at (4,1.5) {$w_2$};
\node[v] (w1) at (6,1.5) {$w_1$};
\node[v] (p) at (0,-.5) {pool};
\foreach \i in {1,2,3,4}{\node[v] (b\i) at ({1.4*\i+.6},-.5) {$b_{\i}$};}
\node[v] (t) at (4,-2.05) {$t$};
\draw[->] (source)--node[lab,above]{$[\lfloor A_3\rfloor,\lceil A_3\rceil]$}(w3);
\draw[->] (w3)--node[lab,above]{$[\lfloor A_2\rfloor,\lceil A_2\rceil]$}(w2);
\draw[->] (w2)--node[lab,above]{$[\lfloor A_1\rfloor,\lceil A_1\rceil]$}(w1);
\draw[->] (source)--node[lab,left]{$B$}(p);
\foreach \a/\b in {3/1,3/2,2/2,2/3,1/3,1/4}{\draw[->,sea] (w\a)--(b\b);}
\draw[->,dashed] (p)--(b1);
\foreach \i in {1,2,3,4}{\draw[->] (b\i)--(t);}
\end{tikzpicture}
\caption{A chain for three levels (the class index is omitted). The arc into $w_2$ carries the combined assignment of levels 1 and 2. The source and sink are labeled src and $t$, respectively. Only sample slot arcs are drawn. All class chains use the same slot vertices. The return arc is omitted.}
\label{fig:chain}
\end{figure}

\subsection{Accounting for setups and geometric rounding}\label{shortdelete}
The volume estimates immediately before Lemma~\ref{prefix} give its two hypotheses with $y_b$ equal to the marked pool volume in slot $b$: $\sum_b y_b=HW\ge dB$. We now use the resulting $V_{ir}$ to construct admissible patterns. Each run of $V_{ir}$ is charged the setup $\st_i\le s_i^{+}$. Runs of length at most $\st_i$ are deleted, which yields admissible patterns; empty slot sets are omitted. This cannot increase the occupied slot count or the run count. For the estimate below, $V_{ir}$ continues to denote the chosen slot set \emph{before} deletion. If $v'_r$ is the ready length in time units, then
\[
 v'_r\ge d|V_{ir}|-N_{ir}\st_i .
\]
Indeed, write $k_{ir}$ for the number of runs before deletion and $b_1,\ldots,b_{k_{ir}}$ for their lengths in slots. The ready length is $v'_r=\sum_{a=1}^{k_{ir}}(db_a-\st_i)_+\ge d|V_{ir}|-k_{ir}\st_i\ge d|V_{ir}|-N_{ir}\st_i$ by Lemma~\ref{prefix}(ii). For each prefix, summing this bound, using (iii) and $\st_i\le s_i^+$, and then applying Lemma~\ref{levels}(i) to the stretched schedule gives (with zero padding where needed)
\begin{align*}
 \sum_{r=1}^h v'_r
 &\ge d\fl{\sum_{r=1}^h a_{ir}/d}-\st_i\sum_{r=1}^h N_{ir}\\
 &\ge \sum_{r=1}^h(a_{ir}-s_i^{+}N_{ir})-d\\
 &\ge H P_h-d\ \ge\ (1+3\eta)P_h .
\end{align*}
The last step uses $P_h\ge p_{i,1}\ge\eta$ for every nonempty prefix, so $d=\eta^2\le\eta P_h$. The chain of Lemma~\ref{prefix} only covers $h\le\nu_i$, whereas \eqref{work} needs every $h\le|J_i|$. For $h>\nu_i$ the levels beyond $\nu_i$ are zero, and the same computation with the prefix $r\le\nu_i$ applies, since Lemma~\ref{levels}(i) gives $\sum_{r\le\nu_i}(a_{ir}-s_i^+N_{ir})\ge HP_h$ for every $h$, with zero padding. The loss for a prefix is additive and independent of $h$, whereas geometric rounding loses a multiplicative factor. For this reason we keep the short jobs of a retained class in the integer program. The estimate loses only \emph{one slot in total} even when the prefix contains many short jobs.

In both retained groups, the $h$ largest ready lengths have sum at least the sum of the first $h$ levels produced. The ready lengths of admissible patterns are multiples of $f$. We apply \eqref{geom} in fine-cell units to the first $h$ levels, padded with zeros, and then select the $h$ largest rounded values. In time units their sum is at least $(1+3\eta)P_h/(1+\eta)\ge P_h$ for the small-setup group, and at least $HP_h/(1+\eta)\ge P_h$ for the large-setup group. Thus all required prefix inequalities still hold. Lemma~\ref{tails} now gives \eqref{work}. Slot capacities and the $B$ reserved slots give \eqref{mach} and \eqref{space}. We have proved the following implication.
\begin{lemma}\label{complete}
If the trial makespan is feasible, the preliminary tests pass and the integer program has a solution.
\end{lemma}

\section{Recovering a schedule from any solution}\label{recover}
This section carries out Part~5 of the overview. The existence argument used an unknown schedule. The construction below needs only the pattern multiplicities. In particular it works for solutions whose tracks are not nested.

\paragraph{Idea.} We create the tracks given by the solution, assign their blocks to machines by Lemma~\ref{intervalassign} and concentrate the free time by Lemma~\ref{compact}. By Lemma~\ref{levels}, the jobs of each retained class can then be processed in its tracks. Two corrections are needed. The program charges small setups only with a rounded-down value, so we insert short windows to restore the full setups. The pooled classes are inserted into the at most $3m$ free intervals, where each interval costs at most one additional setup of length less than $\eta$. All these corrections extend the schedule by $O(\eta)$, which gives a makespan of at most $1+16\eta$ (Lemma~\ref{sound}).

\subsection{Placing the retained classes}
We create the indicated number of copies of each pattern, each of which becomes a track of its own. By \eqref{mach} and Lemma~\ref{intervalassign}, the runs can be assigned to machines. Each track has disjoint runs by definition. We then apply Lemma~\ref{compact} in slot units to the whole reserved lengths. At most $mq$ blocks were present initially. For a copy of pattern $U$, let $R=d|U|$ and $k=k(U)$ be its initial raw length and block count in normalized time. If the new block lengths are $b_1,\ldots,b_{k'}$ with $k'\le k$, Lemma~\ref{compact} gives $\sum_a b_a=R$. Thus the total ready length at charge $\st_i$ is at least $\sum_a(b_a-\st_i)=R-k'\st_i\ge R-k\st_i=f l_i(U)$, since each actual contribution is nonnegative. A newly shortened run of length at most $\st_i$ has zero ready length at the charged setup and may be left idle. 

\paragraph{Unused blocks stay reserved.}
Lemma~\ref{compact}(iii) bounds the gaps outside the \emph{raw} blocks. A short block that is not used for processing must still be marked as reserved, not made available to the pool. Otherwise many additional gaps might arise and the one-setup-per-gap estimate below would fail. The original free volume is unchanged and is at least $Bd$ by \eqref{space}.

Next, we enlarge each slot by inserting a window of length $f$ before it on all machines. If a block uses $b$ slots, its expanded length is $b(d+f)$. Since $s_i\le\st_i+f$ for both retained groups,
\[
 \pos{b(d+f)-s_i}\ \ge\ \pos{bd-\st_i}.
\]
For each expanded block whose old length exceeds $\st_i$, perform the actual uninterrupted setup at its beginning. Blocks with old length at most $\st_i$ can be left idle and still contribute at least their old ready length, namely zero. Consequently the sum of the actual ready lengths of each track is at least its ready length before expansion, regardless of which such short blocks are used. The displayed inequality counts the entire block, so setups spanning several old slot boundaries are harmless. Expanded blocks of one track remain disjoint. By \eqref{work}, Lemma~\ref{tails} and Lemma~\ref{levels}(ii) the flow constructs all jobs of each retained class. The expanded horizon has length
\[
 H+qf=(1+4\eta)(1+\eta)\le1+6\eta.
\]
At most $3m$ free intervals remain and their total length $G$ is at least $Bd\ge W-d$.

\subsection{Inserting the pooled jobs}
All jobs and setups under consideration are shorter than $\eta$. A class may have large total volume. We must not charge a new setup for every job.

\paragraph{A list of setups and jobs.}
We concatenate the pooled classes in an arbitrary order. For each write one setup marker of length $s_i$ followed by its jobs. The list has length $W$. We visit the machines one after another, and the gaps of each machine in chronological order. In a gap of length $g$, reserve the first $\min(g,\eta)$ for restarting a class and consume up to $(g-\eta)_+$ units of list, or the whole remaining list if shorter.
When $g\le\eta$, leave the gap idle. Otherwise, if the next list position is inside a class, pay its setup in the reserved prefix. Complete setup markers within the consumed list pay for their own classes. A marker cut by a boundary is left idle in its partial occurrences. Before any subsequent processing of that class use a fresh setup in the next gap's prefix. This rule also applies if a complete marker ended exactly at the preceding gap boundary. No setup needs to be preempted.

\paragraph{A job never appears on two machines at once.}
A job crossing gaps of the same machine is resumed in chronological order. If a job is unfinished when leaving a machine, remove its remainder from the list and finish it with a fresh setup on that same machine after the common expanded horizon. This includes a job followed only by gaps of length at most $\eta$. There is at most one such completion per machine, so they all fit in a common extra interval of length $2\eta$. The next machine starts with a different job. This precaution is necessary since its first gap could be earlier than the previous machine's last gap.

\paragraph{Bounding what is left.}
Let $W'$ be the unconsumed list length after these removals. Unless the list was exhausted, each gap consumed its allotted length. Consequently
\[
 W'\le\max\{0,W-G+3m\eta\}\le d+3m\eta .
\]
If any jobs remain, discard a partial leading marker and put one full setup before the first remaining job of each class. All jobs in this remaining list are whole: the only job that could have been partially processed at a machine boundary was removed and assigned to that machine in the completion phase. Only the leading class may need an additional setup. The resulting list has length $Z\le W'+\eta$. We regard each setup together with the job following it as one item. All other jobs are items by themselves. Item lengths are at most $2\eta$.

For $Z>0$, assign items whose starting positions lie in $[(a-1)Z/m,aZ/m)$ to machine $a$. A machine receives a consecutive sublist of length at most $Z/m+2\eta$, because only the last item can extend beyond the right boundary. Each machine additionally receives at most one initial setup of length at most $\eta$. These items contain whole jobs. These items are processed after the preceding completions. Their makespan is bounded by
\[
 Z/m+3\eta\le(d+3m\eta+\eta)/m+3\eta\le8\eta .
\]
This covers empty pools and machines without gaps as well.

\begin{lemma}\label{sound}
From any solution of \eqref{mach}--\eqref{work} one can construct a schedule of length at most $1+16\eta$ in normalized units.
\end{lemma}
\begin{proof}
The three successive portions take at most $1+6\eta$, $2\eta$, and $8\eta$. The flow prevents parallel execution in retained classes. The list and the machine-end completions prevent it in pooled classes.
\end{proof}

\paragraph{Summary of the losses.}
The prefix and geometric rounding losses in the existence proof do not require two further extensions of the schedule. The factor $H$ already pays for both. In particular, the chain flow is used only to prove existence, while the actual schedule is recovered from the integer counts. The following table separates the uses of the initial stretch; the losses in the two retained groups are charged in parallel, not added to one another.
\begin{center}
\begin{tabular}{@{}p{.37\linewidth}p{.54\linewidth}@{}}
\toprule
Rounding step & Why the stretch suffices\\
\midrule
Large setups & $4\eta s_i\ge4d$ covers at most $3d$ for endpoint and setup rounding.\\
Small setups with a long job & The prefix floor loses at most $d\le\eta P_h$; $(1+4\eta)P_h-d\ge(1+3\eta)P_h$.\\
Geometric rounding & Dividing either retained-group prefix bound by $1+\eta$ leaves at least $P_h$.\\
\bottomrule
\end{tabular}
\end{center}
The following accounting is in units of the trial makespan.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Step & End time at most\\
\midrule
Grid reservations, before exact setups & $1+4\eta$\\
Expand the slots and fill the gaps & $1+6\eta$\\
Complete one interrupted job per machine & $1+8\eta$\\
Place the remaining whole jobs & $1+16\eta$\\
\bottomrule
\end{tabular}
\end{center}
The bound on the number of gaps is needed only for the last line. Without it, a loss of $\eta$ per gap would have no useful total bound.

\subsection{Worked example: recovering and filling the gaps}\label{worked}
Continue the example of Section~\ref{patternexample} with the raw assignment shown in Figure~\ref{fig:rawexample}.
\paragraph{A machine boundary.}
These three gaps already satisfy the required bound. Each slot grows by a factor $25/24$. The first gap on machine 1 can consume $212\cdot25/24-24=196+5/6$ list units. After the setup marker and nine whole jobs it has consumed $8+5/6$ units of the tenth job. Its remaining $11+1/6$ units are finished on machine 1 in the completion phase, after a fresh setup. Machine 2 starts with job eleven, using its reserved prefix for the setup. It can fit all eight remaining jobs in its first gap. This gap starts earlier than the first gap of machine 1. Removing the unfinished job before changing machines is what makes this order safe.

\paragraph{An explicit assignment of the retained jobs.}
After expansion, $A_1$ and $A_2$ have ready lengths $320\cdot25/24-48$ and $192\cdot25/24-48$. Place the jobs of lengths 260 and 120 on them, respectively. Place 128 units of the long job of $B$ in its first block. The second block has ready length $164\cdot25/24-12-\alpha>130$, enough for the remaining 112 units followed by the job of length 18. The two blocks are disjoint, so the migration is feasible.

\section{Scaling, the search and numerical bounds}\label{numbers}
We now turn the unit-trial construction into an algorithm on binary-encoded input. First remove empty classes. The empty instance is immediate. Let $A=\max_j(p_j+s_{i(j)})$, a lower bound for every schedule. If $m\ge n$, dedicate one machine to each job; this attains $A$. Henceforth $1\le m<n$ and all $p_j,s_i$ in the next lemma are in original units.

\paragraph{Idea.} Sections~\ref{test}--\ref{recover} provide a test for a single guess $T$: every feasible guess is accepted (Lemma~\ref{complete}), and every accepted guess comes with a schedule of length at most $(1+16\eta)T$ (Lemma~\ref{sound}). It remains to choose the guesses. We round all times up to multiples of a unit $u$, so that the new instance has integer times of polynomial size and its optimum grows by at most $M$ units (Lemma~\ref{scale}). A binary search over integer guesses then needs only $O(\log(nKM))$ tests. The test need not be monotone in $T$, since an infeasible guess may also pass; the search therefore only uses that its lower endpoint is rejected and its upper endpoint is accepted.

\begin{lemma}[Small integer instance]\label{scale}
Put
\[
 M=mc+m+n,\qquad u=\frac{A}{KM},\qquad
 \bar p_j=\ceil{p_j/u},\quad \bar s_i=\ceil{s_i/u}.
\]
Each rounded time is at most $KM$. Any feasible schedule of length $C$ yields a schedule for the new instance of length at most $C/u+M$. A schedule for the new instance of length $C'$ gives one for the original instance of length at most $uC'$.
\end{lemma}
\begin{proof}
The individual bounds follow from $p_j,s_i\le A$. We first apply Corollary~\ref{few} and then measure the resulting schedule in units of $u$. Its makespan is at most $C/u$, and it has at most $mc+m$ setups. Rounding each positive setup or processing time up increases its duration by strictly less than one unit; zero setups need no change. At the start of each positive setup we insert one extra unit of common time and extend that setup into the new space. At the start of the first processing piece of each job we insert a further common pause of length one to perform the extra amount of that job. Other machines wait. Unused portions may remain idle.

More precisely, if several starts coincide, give them separate extra intervals in any order before resuming the old processing. A machine already in a setup when a pause occurs can execute its entire rounded setup contiguously at the beginning of its expanded setup interval and idle for the balance. For a positive setup its expanded interval has the original duration plus at least one. Its right endpoint is taken before any extra processing intervals inserted at its original completion time. An extra job piece begins on a machine that is already set up. No other machine processes this job during the extra interval. Thus neither a setup interruption nor parallel processing is needed. The total inserted length is at most $M$.

For the converse, multiply times by $u$. Shorten each setup to its true length, waiting if necessary, and keep only the required processing of each job in its scheduled pieces. Removing surplus work cannot cause an overlap.
\end{proof}

\paragraph{Searching without a monotonicity assumption.}
We test integer guesses $T$ for the scaled instance. We start with the rejected lower endpoint zero and the accepted upper endpoint $\sum_j\bar p_j+\sum_i\bar s_i$, which is feasible by grouping classes on one machine. We run the test for the upper endpoint and store its schedule. We bisect, keeping the schedule at the accepted endpoint, until the endpoints differ by one. By Lemma~\ref{complete}, the rejected endpoint is infeasible. In particular it is smaller than the integer $\ceil{\OPT/u}+M$, which is feasible by Lemma~\ref{scale}. Therefore the final accepted integer $T$ is at most $\ceil{\OPT/u}+M$. This reasoning only uses the two endpoint properties. It also works if an infeasible guess can pass the relaxed test.

The number of calls is $O(\log(2nKM))$ because the initial interval of integer trial values has length at most $(n+c)KM$. To check the accuracy, note that $K\ge24/\varepsilon$ and $K\le25/\varepsilon$ for $0<\varepsilon\le1$, so $\varepsilon/25\le\eta\le\varepsilon/24$. Since $uM=\eta A\le\eta\OPT$ and $u\le\eta\OPT$, the schedule returned in original units satisfies
\[
 C_{\max}\le (1+16\eta)uT
 \le (1+16\eta)(1+2\eta)\OPT
 \le(1+\varepsilon)\OPT .
\]

The product of the two factors equals $1+18\eta+32\eta^2$. For $0<\varepsilon\le1$, its excess over one is at most $(18/24+32/24^2)\varepsilon<\varepsilon$. The lower bound $\eta\ge\varepsilon/25$ also guarantees that $K=O(1/\varepsilon)$ in the running-time analysis.

\paragraph{Integer implementation of a trial.}
We use ticks of length $1/(TK^3)$ in normalized units. A slot has $TK$ ticks, a fine cell has $T$ ticks, and a normalized job of length $\bar p_j/T$ has exactly $K^3\bar p_j$ ticks. A setup similarly uses $K^3\bar s_i$ ticks. Thus comparisons, setup charges, the floor for $B$, and the ceiling in \eqref{work} use integer sums and integer division. For example, the right side of \eqref{work} is
\[
 \ceil{\frac{\sum_{j\in J_i}\max(0,K^3\bar p_j-tT)}{T}} .
\]
The trial horizon is bounded by $(n+c)KM$. All grid coordinates and all capacities in the reconstruction flow are polynomial in $n,K$. Integral max flow and row filling keep the tick grid. In assigning a remaining list to machines, compare $m$ times a starting position with multiples of $Z$ to avoid new denominators. The prefix rounding flow that uses an unknown schedule is an existence proof and is never run by the algorithm.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Upper bound after scaling\\
\midrule
Processing time or setup before the trial & $KM$\\
Integer trial value $T$ & $(n+c)KM$\\
One constructed schedule in ticks & $2TK^3$\\
Reconstruction flow value for one class & $2mTK^3$\\
Number of nonzero pattern counts & $mq$\\
One workload right-hand side & $nQ$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Size of the numbers.}
For unrestricted binary rationals the original input and absolute output times cannot be bounded in magnitude by $\mathrm{poly}(n,K)$ in general. Even one job can be arbitrarily long. Computing $A$ and the ceilings in Lemma~\ref{scale} involves comparisons of products of a constant number of input integers with polynomial factors. This takes $O(L+\log K)$ bits per such integer. There is no need to form a common denominator of all original durations. One can return the integer calendar with its scale $u/K^3$ in original units, using the instruction to stop each setup and job at its true length. If explicit endpoints are desired, a final piece of a job uses the original processing time less the already used integer number of ticks times $u/K^3$. Hence explicit conversion also takes polynomial bit length. For polynomially bounded integer inputs, or polynomially bounded individual numerators and denominators, even these conversions use polynomially bounded numerators and denominators.

The integer programming step needs particular care. The number of possible patterns is exponential. A pattern is stored as a vector of $q$ bits. The next section explains why neither a large numerical pattern index nor an exponentially large bound on a search step is needed as an arithmetic operand.

\section{Solving the integer program}\label{solver}
We include the algorithmic details to make the numerical assertion independent of the internal arithmetic of a general integer programming solver. The matrix has the shared-row and local-row structure of generalized $n$-fold integer programming. The polynomial-time solvability of fixed-block $n$-fold systems was established by De Loera et al.~\cite{dhow}; later work includes the cubic-time algorithm of Hemmecke, Onn and Romanchuk~\cite{hor}, the block-structured algorithms of Eisenbrand, Hunkenschr\"oder and Klein~\cite{ehk}, and the general theory for generalized $n$-fold programs with distinct blocks by Eisenbrand et al.~\cite{ehkklo}, whose bounds give the same exponent for our parameters. Lemma~\ref{zero} below is a simple variant of the Steinitz-type bounds of Eisenbrand and Weismantel~\cite{ew}. Instead of invoking a solver as a black box, we give a bounded augmentation algorithm to ensure that every numerical operand after scaling has polynomial magnitude, not merely polynomial bit length. An \emph{augmentation} is a change to the current integer solution that preserves the equations and bounds and improves the objective. We prove that a short one exists whenever an improvement is possible.

\subsection{An initial feasible point with a penalty}
Let $r=q+1$ be the number of shared rows and $\sigma=|\grid|$ the number of rows local to each retained class. All matrix coefficients have absolute value at most $\Delta=Q$. We convert \eqref{mach} and \eqref{space} to equalities using nonnegative slacks in a separate group of variables. Their right sides are nonnegative by the preliminary volume test. For a local row with right side $\beta$, write
\[
 \text{left side of \eqref{work}}-z+e=\beta,\qquad z,e\in\Z_{\ge0}.
\]
Here $z$ is surplus and $e$ is a shortage. The initial solution has all pattern counts and surpluses zero, shared slacks equal to their right sides and shortages $e=\beta$. Minimize the sum of shortages. We need to know whether it can reach zero.

Summing the $q$ inequalities \eqref{mach} gives $\sum_{i,U}|U|x_{iU}\le mq$. Since every admissible pattern occupies at least one slot, $\sum_{i,U}x_{iU}\le mq$. In particular, we can impose the explicit bound $0\le x_{iU}\le mq$ on each pattern variable without excluding any solution. The number of nonzero pattern variables is at most $mq$ (a support bound). A shared slack is at most $mq$. Each normalized job has $p_j\le1$ by the preliminary tests, so $p_j/f\le K^3\le Q$ and $\beta\le nQ$. Consequently, the bounds $e\le nQ$ and $z\le mqQ$ retain the initial solution and every solution with zero shortage. We impose these bounds. In particular, even though the number of columns may be huge, the sum of the entries of any feasible vector is at most
\begin{equation}\label{boundW}
 W_0=mq+r\,mq+c\sigma(nQ+mqQ).
\end{equation}
The initial objective is at most $c\sigma nQ$. Since the objective is a nonnegative integer and any strict improvement decreases it by at least one, at most $c\sigma nQ$ successful improvements can occur.

\subsection{Short improving steps}
\begin{lemma}[Small zero sum]\label{zero}
Suppose a nonempty multiset of integer vectors in $[-\Delta_0,\Delta_0]^a$ sums to zero, with $a,\Delta_0\ge1$. It contains a nonempty zero-sum submultiset of size at most
\[
 C(a,\Delta_0)=(2\Delta_0+1)^a(a+1)a!\Delta_0^a .
\]
\end{lemma}
\begin{proof}
\emph{Step 1: reduce to finitely many distinct types.} Choose an inclusion-minimal nonempty zero-sum submultiset and write $y$ for its vector of multiplicities of distinct vector types. Let $V$ be the matrix of these types. There are at most $(2\Delta_0+1)^a$ columns and $Vy=0$.

\emph{Step 2: find a short nonnegative integer dependence.} The \emph{support} of a vector is the set of its nonzero coordinates, and $\|x\|_1$ denotes the sum of the absolute values of its coordinates. Among nonzero nonnegative real solutions of $Vw=0$ whose support is contained in the support of $y$, choose one with the fewest nonzero entries. For $k$ columns on this support the rank is $k-1$. Indeed, if the nullspace had dimension at least two, we could move the strictly positive coefficients along an independent null vector, choosing its sign to decrease some coordinate. More explicitly, if $w$ is the chosen positive vector on this support and $z$ is an independent null vector with some negative coordinate, take $\lambda=\min_{j:z_j<0}w_j/(-z_j)>0$. Then $w+\lambda z$ is nonnegative, has a zero coordinate, and cannot be the zero vector because $z$ and $w$ are independent. This contradicts minimality of the support. Thus $k\le a+1$.

We choose $k-1$ linearly independent rows on the support and denote the resulting $(k-1)\times k$ matrix by $V_*$. For each $j$ delete column $j$ and let $g_j$ be $(-1)^j$ times the determinant of what remains. This is the cofactor construction of an integer null vector. At least one of these numbers is nonzero by the rank, since some square submatrix of order $k-1$ is nonsingular. Taking the scalar product with any row of $V_*$ gives zero by expanding a determinant with a duplicated row. Thus $g$ is a null vector for all rows, since the chosen rows span them. Since this nullspace is one-dimensional and contains a positive vector, choose the overall sign to make the vector positive. For $k=1$ the column is zero and we use coefficient one. The determinant of each square submatrix of order $k-1$ is a signed sum of $(k-1)!$ products of $k-1$ entries, each of absolute value at most $\Delta_0$. Thus $|g_j|\le(k-1)!\Delta_0^{k-1}$, and the sum over its $k\le a+1$ nonzero coordinates is at most $(a+1)a!\Delta_0^a$. This also covers the case $k=1$. We have found a nonzero nonnegative integer vector $g$ with $Vg=0$ and this norm bound.

\emph{Step 3: decompose the original multiplicity vector.} Extend $g$ by zeros outside its support. Starting with $y$, subtract the largest real multiple of $g$ that leaves all coordinates nonnegative. This multiple equals the minimum ratio of the current coefficient to $g_j$ over the positive coordinates of $g$. Subtracting it leaves a nonnegative vector in the nullspace of $V$. At least one type disappears. We repeat this on the remaining support. We obtain $y=\sum_j\lambda_j g_j$ with at most $(2\Delta_0+1)^a$ terms. If some $\lambda_j\ge1$, then $g_j\le y$ coordinatewise and minimality of the integer multiset forces $g_j=y$. Otherwise each coefficient is below one and the sum of the norms of the $g_j$ bounds $\|y\|_1$. Both cases give the claim.
\end{proof}

\begin{lemma}[Improvement in two stages]\label{move}
If a feasible integer point $x$ of the bounded equality system admits a better feasible point, it admits a better point $x+g$ with
\[
 \|g\|_1\le R_{\max}:=\min\{2W_0,\ C_1 C_2\},\qquad
 C_1=C(\sigma,\Delta),\qquad C_2=C(r,\Delta C_1).
\]
Only the capped integer $R_{\max}\le2W_0$ is computed by the algorithm; see Section~\ref{cap}.
\end{lemma}
\begin{proof}
Let $x'$ be a better point. We write the difference $x'-x$ as signed unit changes of variables. For each variable all changes have the same sign. In each group the signed local columns sum to zero. Applying Lemma~\ref{zero} repeatedly, we partition the changes into batches of at most $C_1$ units with local sum zero. For the slack group use singletons. Each batch changes the shared rows by a vector in $[-\Delta C_1,\Delta C_1]^r$.

The shared changes of all batches sum to zero. Applying the lemma again, we partition them into collections of at most $C_2$ batches with shared sum zero. Each collection alone preserves every equality. Its new coordinates lie between $x$ and $x'$ because all changes for each variable have the same sign. Thus all bounds hold. At least one collection improves the objective since their improvements add up to a positive number. Its size is at most $C_1 C_2$ and at most $\|x'-x\|_1\le2W_0$.
\end{proof}

\subsection{Finding a step by dynamic programming}
The dynamic program scans the variable groups one at a time, and within a group it scans the columns in a fixed order. The state records the following.
\begin{itemize}
\item the current change of the $r$ shared rows,
\item the current change of the $\sigma$ rows of the active group,
\item the sum of absolute changes already used, between $0$ and $R_{\max}$.
\end{itemize}
It starts with the zero state. At variable $j$, it tries each integer change $a$ with $|a|$ at most the remaining budget and $x_j+a$ within its bounds. For example, if the shared change so far is $v$, the local change is $w$, the used budget is $z$, and the shared and local parts of column $j$ are $A_j$ and $B_j$, the successor state is $(v+aA_j,w+aB_j,z+|a|)$. Its objective change is the old objective change plus $a$ times the objective coefficient of variable $j$. For the separate group of shared slacks, we take $B_j=0$, add $a$ times its column to the row changes and charge $|a|$ to the budget. At equal states keep the smallest objective change and a witnessing list of nonzero changes. To justify this rule, let two partial choices have the same shared and local changes and the same used budget. Every extension to the unprocessed columns that is feasible for one is feasible for the other, since bounds on unprocessed variables depend only on their current values and the budget, and the remaining row equations are identical. If the retained partial choice has smaller objective change, applying the same extension to it cannot give a worse objective. Thus discarding the other choice does not discard an optimal completion. At group boundaries require zero local change, since no later variable affects these rows. At the end insist on zero shared change. A negative objective change gives an improvement. If none exists, Lemma~\ref{move} proves optimality. This is a feasibility algorithm for \eqref{mach}--\eqref{work} since zero penalty is equivalent to feasibility.

Every row change has magnitude at most $\Delta R_{\max}$. Thus one layer has at most
\[
 (R_{\max}+1)(2\Delta R_{\max}+1)^{r+\sigma}
\]
states. By the formula in Lemma~\ref{zero},
\begin{align*}
 \log(2+C_1)&=O(\sigma\log(2\sigma\Delta)),\\
 \log(2+R_{\max})&=O(r\sigma\log(2r\sigma\Delta)),\\
 \log\big((R_{\max}+1)(2\Delta R_{\max}+1)^{r+\sigma}\big)
  &=O((r+\sigma)r\sigma\log(2r\sigma\Delta)).
\end{align*}
Here only $R_{\max}\le C_1C_2$ is used; the cap $R_{\max}\le2W_0$ serves only to bound the magnitude of the numbers and does not enter the state count. One augmentation step therefore takes at most (number of columns)$\,\cdot\,$(states per layer)$\,\cdot\,(2R_{\max}+1)$ elementary state updates, and it is repeated at most $c\sigma nQ$ times per trial and for $O(\log(2nKM))$ trials. There are at most $c\,2^q+2c\sigma+r$ columns. Substitution of $r=O(K^2)$, $\sigma=O(K\log(2K))$ and $\Delta=O(K^3)$ yields
\[
 2^{O(K^5\log^2(2K))}L^{O(1)}
\]
time, including the polynomial number of unit improvements, the search calls and reconstruction. This proves the running time in Theorem~\ref{main}.

\subsection{Avoiding large arithmetic operands}\label{cap}
Only the capped value $R_{\max}$ is used. We compute the formula for $C_1$ with saturation at $2W_0$ after every addition and multiplication. If the result reaches $2W_0$, then $C_1C_2\ge2W_0$ and we immediately set $R_{\max}=2W_0$. Otherwise $C_1$ is exact; compute $C_2$ in the same manner and multiply the two capped values, again saturating at $2W_0$. All relevant factors are positive integers and the formulas are monotone; replacing a factor at least $2W_0$ by the cap cannot alter the final capped result. Even a product just before capping is polynomial in $n,K$. Patterns are enumerated as $q$-bit vectors by binary carry, and we keep only nonzero counts in the solution. A move has at most $R_{\max}$ nonzero entries. States are stored as vectors of small integers, and equal keys are found by sequential scans. Even quadratic overhead in the number of states preserves the bound. This avoids numerical addresses of exponential magnitude. Each state and its witnessing list occupy polynomial space in $n,K$ because $R_{\max}\le2W_0$. Keeping two consecutive layers and the witnesses therefore uses at most $2^{O(K^5\log^2(2K))}L^{O(1)}$ space. The memory use can still be exponential.
\subsection*{Summary of the algorithm}
\begin{enumerate}
\item Given the instance and $\varepsilon$, compute $K$ and $\eta$. Handle the empty instance and the case $m\ge n$ directly. Otherwise form the rounded integer instance by Lemma~\ref{scale}.
\item In the binary search of Section~\ref{numbers}, normalize by the current positive integer trial $T$. Reject $T$ if either preliminary test in Section~\ref{test} fails. Otherwise classify the classes and enumerate admissible patterns, computing their coefficients in \eqref{mach}--\eqref{work}.
\item Use the bounded augmentation algorithm to minimize the sum of shortages. If its minimum is positive, reject the trial. If it is zero, extract the pattern multiplicities and reconstruct a schedule: assign the blocks to machines, concentrate the gaps by Lemma~\ref{compact}, expand the slots, assign retained jobs by flow, and insert pooled jobs as in Section~\ref{recover}. The schedule is stored at the accepted endpoint of the search. Lemma~\ref{complete} proves that rejection certifies infeasibility at $T$; Lemma~\ref{sound} proves the guarantee at acceptance.
\item When the two search endpoints differ by one, return the stored schedule for the accepted endpoint, in original time units, trimming the rounded setups and processing times as in Lemma~\ref{scale}.
\end{enumerate}
The flow in Lemma~\ref{prefix} is solely a proof of existence of admissible pattern counts from a feasible trial schedule; the algorithm does not need such a schedule as input.

\paragraph{Proof of Theorem~\ref{main}.}
Lemmas~\ref{complete} and~\ref{sound} establish the two guarantees of the test. Section~\ref{numbers} proves the approximation ratio, and the dynamic program above proves the time and magnitude bounds.\hfill$\square$

\section{Conclusion}\label{conclusion}
We obtain an EPTAS for preemptive scheduling with class-dependent setups on identical machines. The first structural ingredient replaces machine-specific ready times by tracks that dominate all required prefix processing demands. The second reduces the number of free intervals without decreasing track capacities, so that the total loss for restarting the pooled classes is proportional to the number of machines rather than the number of blocks. Simultaneous prefix rounding uses only one slot of additive loss per prefix, which makes the fine time grid polynomial in $1/\varepsilon$.

An important question is whether the exponent $O(\varepsilon^{-5}\log^2(2/\varepsilon))$ can be reduced, for example by solving the particular configuration integer program more efficiently. It is also natural to investigate uniform machines. The present arguments use identical machine speeds both in the flow criterion and in the exchange of machine suffixes in Lemma~\ref{compact}; a generalization would have to preserve the corresponding speed-dependent capacities.

\paragraph{AI Use.} The results in this paper were obtained with ChatGPT Astra 6.3.

\clearpage
\begingroup\small\setlength{\itemsep}{1pt}
\endgroup
\end{document}